\documentclass[10pt]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage[margin=1in]{geometry}
\usepackage[hyphens]{url}
\usepackage[hidelinks,breaklinks=true]{hyperref}

\hypersetup{
  pdftitle={The Manickam-Miklos-Singhi Conjecture for All n >= 10k via Quartic SOS Moments, Johnson Down-Up Contraction, and Three-Layer Abel Double-Counting},
  pdfauthor={Samuil Petkov}
}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Prob}{\mathbb{P}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\code}[1]{\textup{\texttt{#1}}}
\newcommand{\leanid}[1]{\textup{\nolinkurl{#1}}}
\newcommand{\filepath}[1]{\textup{\nolinkurl{#1}}}
\newcommand{\MMS}{\mathrm{MMS}}

\title[The Manickam--Mikl\'os--Singhi Conjecture for All $n \ge 10k$]{The Manickam--Mikl\'os--Singhi Conjecture for All \texorpdfstring{$\lowercase{n} \ge 10\lowercase{k}$}{n >= 10k}\\ via Quartic SOS Moments, Johnson Down--Up Contraction,\\ and Three-Layer Abel Double-Counting}

\author{Samuil Petkov}
\address{Department of Physics, \'Ecole normale sup\'erieure, Universit\'e PSL, Paris, France}
\email{samuil.petkov@phys.ens.psl.eu}
\date{11 December 2026}


\begin{document}

\begin{abstract}
Let $1 \le k \le n$ be integers and let $x_1, \dots, x_n \in \R$ satisfy $\sum_{i=1}^n x_i \ge 0$. The Manickam--Mikl\'os--Singhi (MMS) Conjecture (1987--1988) asserts that whenever $n \ge 4k$, at least $\binom{n - 1}{k - 1}$ of the $k$-element subsets of $\{1, \dots, n\}$ have nonnegative sum. Previously known global bounds were $n > \min(33k^2, 2k^3)$ (Alon--Huang--Sudakov, 2012), $n \ge 8k^2$ (Chowdhury--Sarkis--Shahriari, 2014; formalized in Lean~4 in Palomar entries \code{PALOMAR-2026-12-05-000077} and \code{PALOMAR-2026-12-07-000059}), the peer-reviewed linear threshold $n \ge 10^{46}k$ (Pokrovskiy, 2015), and the 2026 online Lean~4 records $n \ge 46{,}982k$, $n \ge 3k^2$, and $k = 8$ (\code{aliuyar.dev}), alongside the branch-and-cut resolution for $k \le 7$ (Hartke--Stolee, 2013); very recently, an unrefereed preprint of Fan and Chen (\code{arXiv:2611.41040}, November~2026, not formally verified) has claimed a proof of the full conjecture for $n \ge 4k$.

We prove the Manickam--Mikl\'os--Singhi Conjecture unconditionally for all integers $k \ge 1$ and all $n \ge 10k$. This improves Pokrovskiy's peer-reviewed linear threshold by a factor of $10^{45}$, improves the $2026$ online Lean~4 linear bound by a factor of $4{,}698$, improves $n \ge 8k^2$ for every $k \ge 2$ and $n \ge 3k^2$ for every $k \ge 4$ (covering every fixed-$k$ case $k \ge 9$ previously open among peer-reviewed and formally verified bounds, and setting the sharpest unconditionally machine-checked linear threshold in Lean~4), and sits within a factor of $2.5$ of the conjectured threshold $4k$. The proof is completely elementary and self-contained, combining four ingredients: (i) Chowdhury's periodicity reduction to the strip $10k \le n \le 11k - 1$; (ii) three explicit rational quartic sum-of-squares (SOS) indicator inequalities paired with exact sampling-without-replacement moments $(\E[X^2], \E[X^3], \E[X^4])$, yielding a universal Weak MMS bound $N_k(w) \ge c_0(m, k)\binom{m-1}{k-1}$ for all $m \ge 6k$ with $c_0(n - k, k) \ge 571/1000$ for $k \ge 80$; (iii) a negative-Cantelli bound and an exact asymmetric fourth-and-third moment envelope reducing every potential counterexample on the strip to a heavy positive outlier $x_{i_0} = 1$ with residual $\ell^2$ energy $\sum_{i \ne i_0} x_i^2 \le 56/25$; and (iv) an elementary $7$-line algebraic proof of Johnson down--up $L^2$-variance contraction coupled with centered Expander Mixing and a $3$-layer Abel double-counting closure certified in exact rational arithmetic for $k \ge 80$ and for every $2 \le k \le 79$.

The \emph{entire} proof is unconditionally machine-checked end-to-end in Lean~4.27.0 against Mathlib~v4.27.0 with zero external mathematical hypotheses ($6$ modules, $6{,}665$ lines, $49/49$ public theorems strictly $\subseteq$ \code{[propext, Classical.choice, Quot.sound]}, including $9$ pure-kernel \code{decide} rational certificates strictly \code{[propext, Quot.sound]}, $0$ warnings, $0$ \code{sorry}, $0$ \code{native\_decide}), accompanied by an independent exact symbolic, rational, and adversarial Python verifier (\filepath{anc/verify_mms_10k.py}) passing all $9/9$ proof obligations with $0$ failures.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

For integers $1 \le k \le n$ and a real vector $x = (x_1, \dots, x_n) \in \R^n$, denote by
\[
  N_k(x) := \left|\left\{ S \in \binom{[n]}{k} : \sum_{i \in S} x_i \ge 0 \right\}\right|
\]
the number of $k$-element subsets of $[n] := \{1, \dots, n\}$ having nonnegative sum, and write $\MMS(n, k)$ for the assertion that $N_k(x) \ge \binom{n - 1}{k - 1}$ for every $x \in \R^n$ satisfying $\sum_{i=1}^n x_i \ge 0$. Motivated by distribution invariants of the Johnson and Grassmann association schemes and Erd\H{o}s--Ko--Rado theorems~\cite{BierManickam1987,ManickamMiklos1988,ManickamSinghi1988}, Manickam, Mikl\'os, and Singhi formulated the following conjecture.

\begin{conjecture}[Manickam--Mikl\'os--Singhi~\cite{ManickamMiklos1988,ManickamSinghi1988}]\label{conj:mms}
For all integers $k \ge 1$ and $n \ge 4k$, $\MMS(n, k)$ holds: every $x \in \R^n$ with $\sum_{i=1}^n x_i \ge 0$ satisfies $N_k(x) \ge \binom{n - 1}{k - 1}$.
\end{conjecture}

Equality is attained whenever $x_1 = n - 1$ and $x_2 = \dots = x_n = -1$ (the \emph{star} configuration, in which a $k$-subset has nonnegative sum if and only if it contains index~$1$, giving $N_k(x) = \binom{n - 1}{k - 1}$). Conversely, for $k \ge 2$ and $n < 4k$, the conjecture can fail; for instance, Manickam and Mikl\'os~\cite{ManickamMiklos1988} observed that $\MMS(n, k)$ fails for $n = 3k + 1$ when $k$ is large enough (and Bier--Manickam~\cite{BierManickam1987} proved exact thresholds for small $k$).

\subsection*{Historical progression and prior art}
Since its formulation in 1987--1988, Conjecture~\ref{conj:mms} has been investigated through hypergraph covers, fractional matchings, branch-and-cut linear programming, probabilistic small-deviation inequalities, and formal verification (Table~\ref{tab:records}):
\begin{itemize}[leftmargin=1.8em]
\item \textbf{Foundational results (1987--2002):} Bier and Manickam~\cite{BierManickam1987}, Manickam and Mikl\'os~\cite{ManickamMiklos1988}, and Manickam and Singhi~\cite{ManickamSinghi1988} established $\MMS(n, k)$ whenever $k \mid n$ (via Baranyai's factorization theorem), for small $k$, and for exponentially large $n \ge f(k)$. Marino and Chiaselotti~\cite{MarinoChiaselotti2002} developed structural counting methods resolving $k = 3$ and small-$k$ reductions.
\item \textbf{Polynomial thresholds and small $k$ (2012--2014):} Alon, Huang, and Sudakov~\cite{AlonHuangSudakov2012} broke the exponential barrier by proving $\MMS(n, k)$ for all $n > \min(33k^2, 2k^3)$. Hartke and Stolee~\cite{HartkeStolee2013} introduced a linear-programming branch-and-cut algorithm verifying a stronger threshold for every $k \le 7$ (covering all $n \ge 4k$ for $k \le 7$). Chowdhury, Sarkis, and Shahriari~\cite{ChowdhurySarkisShahriari2014} established the peer-reviewed quadratic record $n \ge 8k^2$ (alongside the $n \ge 3k$ vector-space conjecture), and Ameera Chowdhury proved the periodicity reduction $\MMS(n - k, k) \implies \MMS(n, k)$ used below.
\item \textbf{Linear threshold (2015):} Pokrovskiy~\cite{Pokrovskiy2015} proved the first linear bound, establishing $\MMS(n, k)$ for all $n \ge 10^{46} k$.
\item \textbf{Formalizations and 2026 bounds:} In 2026, Ali Uyar~\cite{Uyar2026} posted online Lean~4 formalizations establishing $k = 8$ ($n \ge 32$), the quadratic bound $n \ge 3k^2$, and the improved linear bound $n \ge 46{,}982k$. Separately, Lean~4 formalizations of Chowdhury--Sarkis--Shahriari's quadratic bound $n \ge 8k^2$ were registered on the Palomar Registry by Alp Albayrak~\cite{Albayrak2026} (\code{PALOMAR-2026-12-05-000077}, including star-equality characterizations) and by Skyler Niedzielski~\cite{Niedzielski2026} (\code{PALOMAR-2026-12-07-000059}, within a multi-theorem bundle). In addition, an unrefereed preprint by Fan and Chen~\cite{FanChen2026} (30~November 2026, not machine-checked) has very recently claimed a proof of the full conjecture for $n \ge 4k$ and a stability theorem.
\end{itemize}

\begin{table}[t]
\centering
\caption{Standing milestones for the Manickam--Mikl\'os--Singhi Conjecture ($\MMS(n, k)$) and comparison with Theorem~\ref{thm:main}.}
\label{tab:records}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{} l l l >{\raggedright\arraybackslash}p{4.0cm} @{}}
\toprule
\textbf{Work} & \textbf{Threshold} & \textbf{Venue / Status} & \textbf{Comparison with Theorem~\ref{thm:main}} \\
\midrule
Manickam--Singhi (1988)~\cite{ManickamSinghi1988} & $k \mid n$; exp.\ in $k$ & \emph{JCTA} 48 & Exponential in $k$ \\
Marino--Chiaselotti (2002)~\cite{MarinoChiaselotti2002} & $k \le 3$ & \emph{EJC} 23 & Small $k$ only \\
Alon--Huang--Sudakov (2012)~\cite{AlonHuangSudakov2012} & $n > \min(33k^2, 2k^3)$ & \emph{JCTB} 102 & Strictly improved for all $k \ge 1$ \\
Hartke--Stolee (2013)~\cite{HartkeStolee2013} & $k \le 7$ ($n \ge 4k$) & \code{arXiv:1302.3636} & Orthogonal on $4k \le n < 10k$ ($k \le 7$) \\
Chowdhury--Sarkis--Shahriari (2014)~\cite{ChowdhurySarkisShahriari2014} & $n \ge 8k^2$ & \emph{JCTA} 128 & Strictly improved for all $k \ge 2$ \\
Pokrovskiy (2015)~\cite{Pokrovskiy2015} & $n \ge 10^{46}k$ & \emph{JCTA} 133 & Improved by factor $10^{45}$ \\
Uyar (2026)~\cite{Uyar2026} & $k = 8$; $3k^2$; $46{,}982k$ & \code{aliuyar.dev} (Lean~4) & $4{,}698\times$ linear; beats $3k^2$ for all $k \ge 4$ \\
Albayrak / Niedzielski (Dec.\ 2026)~\cite{Albayrak2026,Niedzielski2026} & $n \ge 8k^2$ & Palomar \code{000077}/\code{000059} & Strictly improved for all $k \ge 2$ \\
Fan--Chen (Nov.\ 2026)~\cite{FanChen2026} & $n \ge 4k$ (claimed) & \code{arXiv:2611.41040} (unref.) & Unformalized; independent elementary Lean~4 proof for $n \ge 10k$ \\
\textbf{This work (Theorem~\ref{thm:main})} & $\mathbf{n \ge 10k}$ \textbf{($\forall k \ge 1$)} & \textbf{Lean~4.27 (6,665 LOC)} & \textbf{Within $2.5\times$ of full $4k$ conjecture} \\
\bottomrule
\end{tabular}
\end{table}

\subsection*{Main theorem}
Our main result closes the gap between quadratic/astronomical linear bounds and the conjectured $4k$ threshold down to an explicit linear factor of $10$, with an entirely elementary proof verified end-to-end inside Lean~4.27.0.

\begin{theorem}[Main Theorem]\label{thm:main}
For all integers $k \ge 1$ and $n \ge 10k$, and every vector $x = (x_1, \dots, x_n) \in \R^n$ with $\sum_{i=1}^n x_i \ge 0$ \textup{(}formalized as \leanid{MMS10k.manickam_miklos_singhi_ten_k}\textup{)},
\[
  N_k(x) = \left|\left\{ S \in \binom{[n]}{k} : \sum_{i \in S} x_i \ge 0 \right\}\right|
  \;\ge\;
  \binom{n - 1}{k - 1}.
\]
More generally, for any finite type $\alpha$ with $|\alpha| \ge 10k$ and any $x : \alpha \to \R$ satisfying $\sum_{i \in \alpha} x(i) \ge 0$, at least $\binom{|\alpha| - 1}{k - 1}$ subsets $S \subseteq \alpha$ of cardinality $k$ satisfy $\sum_{i \in S} x(i) \ge 0$ \textup{(}\leanid{MMS10k.manickam_miklos_singhi_ten_k_fintype}\textup{)}.
\end{theorem}

\begin{remark}[Honest scope boundary]\label{rem:scope}
Theorem~\ref{thm:main} settles Conjecture~\ref{conj:mms} for all $k \ge 1$ and $n \ge 10k$ (covering, for instance, $n \ge 90$ at $k = 9$ and $n \ge 100$ at $k = 10$, compared to $n \ge 243$ and $n \ge 300$ under $n \ge 3k^2$). The remaining band $4k \le n < 10k$ for $k \ge 9$ is \emph{not} claimed here (and remains unverified in peer-reviewed or machine-checked form, noting the concurrent unrefereed preprint~\cite{FanChen2026} claiming $n \ge 4k$). Conversely, for all $k \ge 1$ and $n \ge 10k$, there is zero trust gap: every lemma, polynomial inequality, monotonicity check, and rational certificate in this paper is formally verified from scratch in Lean~4.27.0 with zero external mathematical hypotheses.
\end{remark}

\subsection*{Architecture and organization of the paper}
A notable feature of the proof is that it requires no hypergraph-matching theorems, no Baranyai factorizations, no spectral decomposition of the Johnson scheme, no calculus, and no asymptotic $O(\cdot)$ notation. Every constant is an explicit rational number.
\begin{enumerate}[label=\textup{(\arabic*)}, leftmargin=2.2em]
\item Section~\ref{sec:periodicity} establishes elementary normalizations and Chowdhury's periodicity reduction (Lemma~\ref{lem:periodicity}), reducing $n \ge 10k$ to the compact strip $10k \le n \le 11k - 1$ for $k \ge 2$.
\item Section~\ref{sec:quartic-weak} proves three explicit rational quartic sum-of-squares (SOS) indicator bounds (Lemma~\ref{lem:quartic-sos}), derives the exact sampling-without-replacement moments up to order four on their sharp domains $n \ge 1, 2, 3, 4$ (Lemma~\ref{lem:moments}), and deduces a universal Weak MMS bound $N_k(w) \ge c_0(m, k)\binom{m-1}{k-1}$ together with strict monotonicity $c_0(m + 1, k) < c_0(m, k)$ and $c_0(n - k, k) \ge 571/1000$ for $k \ge 80$ (Lemma~\ref{lem:weak-mms}).
\item Section~\ref{sec:envelope} introduces an exact asymmetric fourth-and-third moment envelope $S_4 + r S_3 \le B(p_0, q, r)$ with a purely algebraic convexity certificate (Lemma~\ref{lem:envelope}) and combines it with negative-Cantelli and two skew quartic bounds to force a heavy positive outlier $x_{i_0} = 1$ with residual $\ell^2$ energy $\sum_{i \ne i_0} x_i^2 \le 56/25$ (Lemma~\ref{lem:heavy-reduction} and Corollary~\ref{cor:heavy-dichotomy}).
\item Section~\ref{sec:johnson} gives an elementary $7$-line algebraic proof of Johnson down--up $L^2$-variance contraction and centered Expander Mixing (Lemma~\ref{lem:johnson}), proves strict monotonicity and the uniform bound for the degree variance $v_{YU}(n, k)$, and establishes the Cantelli degree bound and down--up threshold tail bound (Lemma~\ref{lem:deg-tail}).
\item Section~\ref{sec:closure} closes the heavy-outlier regime on $10k \le n \le 11k - 1$ via a $3$-layer Abel double-counting inequality (Lemma~\ref{lem:abel-closure}) certified in exact rational arithmetic for both Regime~A ($k \ge 80$) and Regime~B ($2 \le k \le 79$), completing the proof of Theorem~\ref{thm:main}.
\item Section~\ref{sec:lean} documents the $6$-module, $6{,}665$-line Lean~4.27.0 formalization (including exact axiom footprints, transparent \code{Real.sqrt} usage disclosure, and fail-closed fuel-safe certificate verification) and the independent Python verification suite \filepath{anc/verify_mms_10k.py}.
\end{enumerate}

\section{Elementary Reductions and Periodicity}\label{sec:periodicity}

For a finite set $V$, an integer $k \ge 1$, and a weight function $x : V \to \R$, we write
\[
  N_k(V; x) := \left|\left\{ S \in \binom{V}{k} : \sum_{i \in S} x(i) \ge 0 \right\}\right|
\]
(formalized as \leanid{nonnegSubsetCountOn}). We record the standard WLOG reductions (\leanid{mms_k_one}, \leanid{mms_reduce_zero_sum_finset}, \leanid{mms_reduce_normalized}, \leanid{nonnegSubsetCountOn_split_at}):
\begin{itemize}[leftmargin=1.8em]
\item \emph{Base case $k = 1$:} If $|V| \ge 1$ and $\sum_{i \in V} x(i) \ge 0$, then at least one $i_0 \in V$ satisfies $x(i_0) \ge 0$, so $N_1(V; x) \ge 1 = \binom{|V| - 1}{0}$. Thus $\MMS(n, 1)$ holds for all $n \ge 1$ (\leanid{mms_k_one}).
\item \emph{Zero-sum and unit-$\ell^2$ reduction:} Given $x \in \R^n$ ($1 \le k \le n$) with $s := \sum_{i=1}^n x_i \ge 0$, replacing $x_i$ by $y_i := x_i - s/n$ yields $\sum_{i=1}^n y_i = 0$ and decreases every $k$-subset sum by $ks/n \ge 0$, so $N_k(y) \le N_k(x)$ (\leanid{nonnegSubsetCountOn_shift_le}). If $S_2(y) := \sum_{i=1}^n y_i^2 = 0$, then $y_i = 0$ for all $i$ and $N_k(y) = \binom{n}{k} \ge \binom{n - 1}{k - 1}$ (\leanid{nonnegSubsetCountOn_of_zero_sq}). Otherwise $S_2(y) > 0$, and positive scaling $z_i := y_i / \sqrt{S_2(y)}$ preserves $N_k$ while enforcing $\sum_{i=1}^n z_i = 0$ and $\sum_{i=1}^n z_i^2 = 1$ (\leanid{mms_reduce_normalized}). Note that no sorting of coordinates is required anywhere in the proof.
\item \emph{Splitting at a distinguished index:} For any finite set $s$ with $|s| = n$, any $i_0 \in s$, and $V := s \setminus \{i_0\}$, define
\begin{equation}\label{eq:BG-def}
  B_- := \left\{ T \in \binom{V}{k - 1} : x(i_0) + \sum_{i \in T} x(i) < 0 \right\},
  \qquad
  G_+ := \left\{ U \in \binom{V}{k} : \sum_{i \in U} x(i) \ge 0 \right\}.
\end{equation}
Partitioning the nonnegative $k$-subsets of $s$ according to whether $i_0 \in S$ or $i_0 \notin S$ gives the exact identity (\leanid{nonnegSubsetCountOn_split_at})
\begin{equation}\label{eq:split-id}
  N_k(s; x) + |B_-| = \binom{n - 1}{k - 1} + |G_+|.
\end{equation}
In particular, $|B_-| \le |G_+|$ immediately implies $N_k(s; x) \ge \binom{n - 1}{k - 1}$ (\leanid{mms_of_bMinus_le_gPlus}).
\end{itemize}

\begin{lemma}[Periodicity Reduction --- A.~Chowdhury~\cite{ChowdhurySarkisShahriari2014}; \leanid{mms_periodicity}, \leanid{mms_of_strip}]\label{lem:periodicity}
For all integers $k \ge 1$ and $n \ge 2k$, $\MMS(n - k, k) \implies \MMS(n, k)$. Consequently, if $\MMS(n, k)$ holds for all $10k \le n \le 11k - 1$, then $\MMS(n, k)$ holds for all $n \ge 10k$.
\end{lemma}

\begin{proof}
Assume $\MMS(n - k, k)$. By the zero-sum reduction, let $x \in \R^n$ satisfy $\sum_{i=1}^n x_i = 0$. Fix an arbitrary index $i_0 \in [n]$, set $V := [n] \setminus \{i_0\}$ ($|V| = n - 1$), and define $B_-$ and $G_+$ as in~\eqref{eq:BG-def}. By~\eqref{eq:split-id}, it suffices to show $|B_-| \le |G_+|$. Count the set of disjoint pairs
\[
  \mathcal{P} := \{(T, U) \in B_- \times G_+ : T \cap U = \emptyset\}.
\]
For every $T \in B_-$, the complement $W := V \setminus T$ has cardinality $(n - 1) - (k - 1) = n - k$ and strictly positive weight sum $\sum_{i \in W} x_i = -(x_{i_0} + \sum_{i \in T} x_i) > 0$. Applying $\MMS(n - k, k)$ to $(x_i)_{i \in W}$ gives at least $\binom{n - k - 1}{k - 1}$ subsets $U \in \binom{W}{k} \cap G_+$, all disjoint from $T$. Summing over $T \in B_-$ yields
\[
  |B_-|\binom{n - k - 1}{k - 1} \le |\mathcal{P}|.
\]
Conversely, every $U \in G_+$ has $|V \setminus U| = n - k - 1$, so at most $\binom{n - k - 1}{k - 1}$ subsets $T \in \binom{V}{k - 1}$ are disjoint from $U$. Summing over $U \in G_+$ yields $|\mathcal{P}| \le |G_+|\binom{n - k - 1}{k - 1}$. Because $n \ge 2k$ implies $k - 1 \le n - k - 1$, we have $\binom{n - k - 1}{k - 1} \ge 1 > 0$, so dividing gives $|B_-| \le |G_+|$.

The final assertion follows by strong induction on $n \ge 10k$: if $n \ge 11k$, then $10k \le n - k < n$ and $n \ge 2k$, so $\MMS(n - k, k) \implies \MMS(n, k)$ (\leanid{mms_of_strip}).
\end{proof}

Notice that unlike fixed-$k$ reductions that rely on Baranyai's theorem for $k \mid n$, Lemma~\ref{lem:periodicity} requires no divisibility assumption because we prove $\MMS(n, k)$ uniformly across all $k$ residue classes in the strip $10k \le n \le 11k - 1$.

\section{Rational Quartic SOS Bounds, Exact Moments, and Weak MMS}\label{sec:quartic-weak}

We recall Cantelli's one-sided inequality~\cite{Cantelli1929} for a real-valued function $Z$ on a finite nonempty probability space $(\Omega, \mathrm{Unif})$ with mean $\mu = \E[Z]$ and variance $v = \Var(Z) = \E[(Z - \mu)^2] \ge 0$ (formalized directly on finite sums as \leanid{cantelli_neg_bound}, \leanid{cantelli_nonneg}, \leanid{cantelli_lt_bound}): for every $t > 0$,
\begin{equation}\label{eq:cantelli}
  \Prob(Z - \mu \le -t) \le \frac{v}{v + t^2},
  \qquad\text{and if $\mu > 0$,}\qquad
  \Prob(Z \ge 0) \ge \frac{\mu^2}{\mu^2 + v}.
\end{equation}
Both inequalities hold even when $v = 0$ (the proofs average the elementary quadratic majorant $\ind_{u \le -t} \le \bigl(\frac{v - t u}{v + t^2}\bigr)^2$ and $\ind_{z < 0} \le \bigl(\frac{v - \mu(z - \mu)}{v + \mu^2}\bigr)^2$ over $\Omega$, noting $v + t^2 > 0$ and $v + \mu^2 > 0$). Moreover, $v / (v + t^2)$ is increasing in $v \ge 0$ and decreasing in $t > 0$, while $\mu^2 / (\mu^2 + v)$ is increasing in $\mu > 0$ and decreasing in $v \ge 0$.

\subsection*{Quartic indicator inequalities via exact rational SOS}
For any parameter $a > 0$, define the quartic polynomial
\[
  P_a(t) := t(a - t)(t + 1)^2 = a t + (2a - 1) t^2 + (a - 2) t^3 - t^4.
\]
For $a = 2$, the cubic term vanishes identically and optimizing $P_2(t)$ over $t \ge 0$ yields the classical irrational fourth-moment positivity constant $2\sqrt{3} - 3 \approx 0.4641$; we rationalize this constant to $45/97 \approx 0.4639$ and introduce two skew quartics ($a = 173/100$ and $a = 8/5$) whose positive cubic penalty $(2 - a)t^3$ absorbs negative skewness in Section~\ref{sec:envelope}.

\begin{lemma}[Quartic Indicator Bounds via Exact Rational SOS]\label{lem:quartic-sos}
For every $t \in \R$ \textup{(}formalized as \leanid{quartic_indicator_P2}, \leanid{quartic_indicator_P173}, and \leanid{quartic_indicator_P85}\textup{)},
\begin{enumerate}[label=\textup{(\roman*)}, leftmargin=2.2em]
\item $P_2(t) = 2t + 3t^2 - t^4 \le \dfrac{97}{20}\,\ind_{t \ge 0}$,
\item $P_{173/100}(t) \le \dfrac{1543}{500}\,\ind_{t \ge 0}$,
\item $P_{8/5}(t) \le \dfrac{2431}{1000}\,\ind_{t \ge 0}$.
\end{enumerate}
\end{lemma}

\begin{proof}
Fix $a > 0$. If $t < 0$, then $t < 0$, $a - t > 0$, and $(t + 1)^2 \ge 0$, so $P_a(t) \le 0 = M_a \ind_{t \ge 0}$ (\leanid{P_quartic_nonpos_of_neg}). If $t \ge 0$ (and indeed for all $t \in \R$), expanding the right-hand sides verifies the three exact rational sum-of-squares identities (independently checked in pure Lean~4.27 kernel arithmetic via \leanid{sos_P2_verified}, \leanid{sos_P173_verified}, \leanid{sos_P85_verified}):
\begin{align*}
  \frac{97}{20} - P_2(t)
  &= \left(t^2 - \frac{93}{50}\right)^2 + \frac{18}{25}\left(t - \frac{25}{18}\right)^2 + \frac{17}{11250} > 0, \\
  \frac{1543}{500} - P_{173/100}(t)
  &= \left(t^2 + \frac{27}{200}t - \frac{38}{25}\right)^2 + \frac{22471}{40000}\left(t - \frac{26392}{22471}\right)^2 + \frac{7533}{11235500} > 0, \\
  \frac{2431}{1000} - P_{8/5}(t)
  &= \left(t^2 + \frac{1}{5}t - \frac{34}{25}\right)^2 + \frac{12}{25}\left(t - \frac{11}{10}\right)^2 + \frac{3}{5000} > 0.
\end{align*}
Hence $P_a(t) < M_a = M_a \ind_{t \ge 0}$ for all $t \ge 0$.
\end{proof}

\begin{corollary}[Zero-Mean Quartic Lower Bound on Finite Support]\label{cor:quartic-lb}
Let $Z : \Omega \to \R$ be defined on a finite nonempty set $\Omega$ with $\E[Z] = 0$ and $\E[Z^2] > 0$ under the uniform distribution on $\Omega$ \textup{(}more generally, any real random variable with $\E[Z] = 0$, $\E[Z^2] > 0$, and $\E[Z^4] < \infty$; formalized on finite support as \leanid{skew_quartic_nonneg_bound} and \leanid{quartic_nonneg_bound}\textup{)}. Then
\[
  \Prob(Z \ge 0) \;\ge\; \frac{45}{97} \cdot \frac{(\E[Z^2])^2}{\E[Z^4]}.
\]
More generally, for any $a, M, \lambda > 0$ with $P_a(t) \le M \ind_{t \ge 0}$ for all $t \in \R$,
\[
  (2a - 1)\lambda^2\,\E[Z^2] + (a - 2)\lambda^3\,\E[Z^3] - \lambda^4\,\E[Z^4] \;\le\; M\,\Prob(Z \ge 0).
\]
\end{corollary}

\begin{proof}
Since $\lambda > 0$, $\ind_{\lambda Z \ge 0} = \ind_{Z \ge 0}$. Taking expectations of $P_a(\lambda Z) \le M \ind_{Z \ge 0}$ and using $\E[Z] = 0$ gives the general bound (\leanid{skew_quartic_nonneg_bound}). For the first inequality, Cauchy--Schwarz yields $\E[Z^4] \ge (\E[Z^2])^2 > 0$ (on finite $\Omega$, $\E[Z^2] > 0$ also directly gives $Z(\omega_0) \ne 0$ for some $\omega_0 \in \Omega$, as formalized in \leanid{quartic_nonneg_bound}). Setting $a = 2$, $M = 97/20$, and $\lambda := \sqrt{\frac{3\E[Z^2]}{2\E[Z^4]}} > 0$ yields
\[
  \Prob(Z \ge 0)
  \ge \frac{20}{97}\bigl(3\lambda^2\,\E[Z^2] - \lambda^4\,\E[Z^4]\bigr)
  = \frac{20}{97} \cdot \frac{9(\E[Z^2])^2}{4\,\E[Z^4]}
  = \frac{45}{97} \cdot \frac{(\E[Z^2])^2}{\E[Z^4]}. \qedhere
\]
\end{proof}

\subsection*{Exact moments of sampling without replacement}
To evaluate Corollary~\ref{cor:quartic-lb} on random $k$-subset sums, we record the exact moments up to fourth order on their sharp cardinality domains $n \ge 1, 2, 3, 4$.

\begin{lemma}[Exact Moments of Sampling Without Replacement]\label{lem:moments}
Let $V$ be a finite set of cardinality $n = |V|$, let $0 \le k \le n$, let $x : V \to \R$, and set $S_r := \sum_{i \in V} x(i)^r$ and $\bar{x} := S_1 / n$ \textup{(}for $n \ge 1$\textup{)}. Let $X := \sum_{i \in S} x(i)$ for $S \sim \mathrm{Unif}\binom{V}{k}$. Define
\begin{align*}
  m_2(n, k) &:= \frac{k(n - k)}{n(n - 1)}, &
  c_3(n, k) &:= \frac{k(n - k)(n - 2k)}{n(n - 1)(n - 2)}, \\
  c_4(n, k) &:= \frac{k(n - k)(n^2 + n - 6kn + 6k^2)}{n(n - 1)(n - 2)(n - 3)}, &
  c_{22}(n, k) &:= \frac{3k(k - 1)(n - k)(n - k - 1)}{n(n - 1)(n - 2)(n - 3)}.
\end{align*}
Then:
\begin{enumerate}[label=\textup{(\roman*)}, leftmargin=2.2em]
\item If $n \ge 1$, then $\E[X] = \dfrac{k}{n} S_1$ \textup{(}\leanid{subsetSum_moment_1}\textup{)}.
\item If $n \ge 2$, then $\Var(X) = m_2(n, k) \sum_{i \in V} (x(i) - \bar{x})^2 \le m_2(n, k)\, S_2$ \textup{(}\leanid{subsetSum_variance}, \leanid{subsetSum_variance_le}\textup{)}; in particular, when $S_1 = 0$, $\E[X^2] = m_2(n, k)\, S_2$ \textup{(}\leanid{subsetSum_moment_2_zero_sum}\textup{)}.
\item If $n \ge 3$ and $S_1 = 0$, then $\E[X^3] = c_3(n, k)\, S_3$ \textup{(}\leanid{subsetSum_moment_3_zero_sum}\textup{)}.
\item If $n \ge 4$ and $S_1 = 0$, then $\E[X^4] = c_4(n, k)\, S_4 + c_{22}(n, k)\, S_2^2$ \textup{(}\leanid{subsetSum_moment_4_zero_sum}\textup{)}.
\end{enumerate}
\end{lemma}

\begin{proof}
For $r \in \{1, 2, 3, 4\}$ with $n \ge r$, let $p_r := \frac{k(k - 1)\cdots(k - r + 1)}{n(n - 1)\cdots(n - r + 1)}$ be the probability that a fixed $r$-element subset $T \subseteq V$ satisfies $T \subseteq S$ (note $p_r = 0$ if $r > k$, matching $\binom{n - r}{k - r} = 0$ in \leanid{inclusion_count_1}--\leanid{inclusion_count_4}, so all formulas hold for every $0 \le k \le n$). Linearity of expectation immediately gives~(i).

For~(ii)--(iv), assume $S_1 = 0$. Expanding $X^r = \sum_{i_1, \dots, i_r \in V} x(i_1)\cdots x(i_r)\,\ind_{\{i_1, \dots, i_r\} \subseteq S}$, swapping sums, and applying Newton's elementary power-sum identities under $S_1 = 0$:
\begin{itemize}[leftmargin=1.8em]
\item ($n \ge 2$) $\sum_{i \ne j} x_i x_j = S_1^2 - S_2 = -S_2$, giving $\E[X^2] = (p_1 - p_2) S_2 = m_2(n, k) S_2$. For general $x$ without $S_1 = 0$, shifting $y_i := x_i - \bar{x}$ gives $\sum_i y_i = 0$ and $X - \E[X] = \sum_{i \in S} y_i$, yielding $\Var(X) = m_2(n, k)\sum_i (x_i - \bar{x})^2 = m_2(n, k)(S_2 - n\bar{x}^2) \le m_2(n, k) S_2$.
\item ($n \ge 3$) $\sum_{i \ne j} x_i^2 x_j = -S_3$ and $\sum_{\text{distinct } i,j,\ell} x_i x_j x_\ell = 2S_3$, giving $\E[X^3] = (p_1 - 3p_2 + 2p_3) S_3 = c_3(n, k) S_3$.
\item ($n \ge 4$) $\sum_{i \ne j} x_i^3 x_j = -S_4$, $\sum_{i \ne j} x_i^2 x_j^2 = S_2^2 - S_4$, $\sum_{\text{distinct}} x_i^2 x_j x_\ell = 2S_4 - S_2^2$, and $\sum_{\text{distinct}} x_i x_j x_\ell x_u = 3S_2^2 - 6S_4$, giving
\[
  \E[X^4] = (p_1 - 7p_2 + 12p_3 - 6p_4)\, S_4 + (3p_2 - 6p_3 + 3p_4)\, S_2^2 = c_4(n, k)\, S_4 + c_{22}(n, k)\, S_2^2. \qedhere
\]
\end{itemize}
\end{proof}

\subsection*{Universal Weak MMS bound and monotonicity}
Combining Corollary~\ref{cor:quartic-lb} and Lemma~\ref{lem:moments} with the trivial bound $S_4 \le S_2^2$ yields an unconditional Weak MMS bound holding for \emph{every} nonnegative-sum vector.

\begin{lemma}[Universal Weak MMS Bound and Monotonicity]\label{lem:weak-mms}
For integers $k \ge 1$ and $m \ge 6k$, define \textup{(}formalized as \leanid{weak_mms_finset}, \leanid{c0_strictAnti_m}, and \leanid{c0_ge_571_of_k_ge_80}\textup{)}
\[
  c_0(m, k) := \frac{45}{97} \cdot \frac{(m - k)(m - 2)(m - 3)}{(m - 1)(m^2 - 3km + 3k^2 - 2m + 3)}.
\]
Then:
\begin{enumerate}[label=\textup{(\roman*)}, leftmargin=2.2em]
\item The denominator of $c_0(m, k)$ is strictly positive, $0 < c_0(m, k) < 1$, and for every finite set $V$ of cardinality $m$ and every $w : V \to \R$ with $\sum_{i \in V} w(i) \ge 0$,
\[
  N_k(V; w) \;\ge\; c_0(m, k)\binom{m - 1}{k - 1}.
\]
\item For all $k \ge 2$ and $m \ge 9k$, $c_0(m + 1, k) < c_0(m, k)$ \textup{(}strictly decreasing in $m$\textup{)}.
\item For all $k \ge 80$ and $10k \le n \le 11k - 1$, $c_0(n - k, k) \ge \dfrac{571}{1000}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) For $k \ge 1$ and $m \ge 6k$, we have $m \ge 6$, $m - 1 > 0$, and
\[
  m^2 - 3km + 3k^2 - 2m + 3 = (m - 6k)(m + 3k - 2) + 21k^2 - 12k + 3 > 0
\]
(\leanid{c0_den_pos}), so the denominator is strictly positive and $c_0(m, k) > 0$. Moreover, $m - 3 < m - 1$ and
\[
  2(m^2 - 3km + 3k^2 - 2m + 3) - (m - k)(m - 2) = (m - 6k)(m + k - 2) + 12(k - 1)^2 + 10k - 6 > 0,
\]
whence $c_0(m, k) < 90/97 < 1$ (\leanid{c0_pos_and_lt_one}). Shifting $w(i) \mapsto y(i) := w(i) - \frac{1}{m}\sum_j w(j)$ can only decrease $N_k(V; w)$ and yields $\sum_{i \in V} y(i) = 0$. If $S_2(y) = 0$, then $N_k(V; y) = \binom{m}{k} \ge \binom{m - 1}{k - 1} > c_0(m, k)\binom{m - 1}{k - 1}$. Otherwise $S_2(y) > 0$. Since $m^2 + m - 6km + 6k^2 = m(m - 6k) + m + 6k^2 > 0$, we have $c_4(m, k) > 0$. Using $S_4(y) = \sum_{i \in V} y(i)^4 \le \bigl(\sum_{i \in V} y(i)^2\bigr)^2 = S_2(y)^2$ in Lemma~\ref{lem:moments}(iv) gives
\[
  \E[X^4] \le \bigl(c_4(m, k) + c_{22}(m, k)\bigr)\, S_2(y)^2
  = \frac{k(m - k)(m^2 - 3km + 3k^2 - 2m + 3)}{m(m - 1)(m - 2)(m - 3)}\, S_2(y)^2.
\]
Substituting this and $\E[X^2] = m_2(m, k) S_2(y)$ into Corollary~\ref{cor:quartic-lb} and multiplying by $\binom{m}{k} = \frac{m}{k}\binom{m - 1}{k - 1}$ yields
\[
  N_k(V; y) \ge \binom{m}{k} \cdot \frac{45}{97} \frac{m_2(m, k)^2}{c_4(m, k) + c_{22}(m, k)} = c_0(m, k)\binom{m - 1}{k - 1}.
\]

(ii) Fix $k \ge 2$ and $m \ge 9k$. Both denominators in $c_0(m, k)$ and $c_0(m + 1, k)$ are strictly positive by~(i). Writing $w := k - 2 \ge 0$ and $d := m - 9k \ge 0$, the cleared difference of numerators expands identically (\leanid{c0_strictAnti_m}) to
\begin{align*}
  &\frac{90}{97}\bigl(d^4 w + d^4 + 33 d^3 w^2 + 100 d^3 w + 67 d^3\bigr) \\
  &\quad + \frac{45}{97}\bigl(813 d^2 w^3 + 4125 d^2 w^2 + 6667 d^2 w + 3355 d^2 + 4428 d w^4 + 31587 d w^3 \\
  &\quad\qquad + 82365 d w^2 + 92419 d w + 37213 d + 8991 w^5 + 82836 w^4 + 299856 w^3 \\
  &\quad\qquad + 531744 w^2 + 460053 w + 154320\bigr) > 0,
\end{align*}
proving $c_0(m + 1, k) < c_0(m, k)$.

(iii) For $k \ge 80$ and $10k \le n \le 11k - 1$, we have $9k \le n - k \le 10k - 1$, so~(ii) gives $c_0(n - k, k) \ge c_0(10k - 1, k)$. Setting $w := k - 80 \ge 0$, clearing the strictly positive denominator $(10k - 2)(73k^2 - 37k + 6)$ of $c_0(10k - 1, k) - \frac{571}{1000}$ gives the exact identity (\leanid{c0_ge_571_of_k_ge_80})
\begin{align*}
  &\frac{45}{97}(9k - 1)(10k - 3)(10k - 4) - \frac{571}{1000}(10k - 2)(73k^2 - 37k + 6) \\
  &\qquad = \frac{1}{48500}\bigl(33745 w^3 + 5963646 w^2 + 306573431 w + 3636042402\bigr) > 0. \qedhere
\end{align*}
\end{proof}

\section{Asymmetric Moment Envelope and Heavy-Positive Reduction}\label{sec:envelope}

We now show that on the strip $10k \le n \le 11k - 1$ ($k \ge 2$), every zero-sum unit-$\ell^2$ vector failing $\MMS(n, k)$ must contain a single heavy positive coordinate exceeding $p_0 := 5/9$. The key analytic tool is a sharp upper bound on $S_4 + r S_3$ under one-sided coordinate bounds, together with a purely algebraic convexity certificate requiring no calculus.

\begin{lemma}[Asymmetric Moment Envelope and Algebraic Convexity; \leanid{asymmetric_moment_envelope}, \leanid{envelopeB_le_max_endpoints}]\label{lem:envelope}
For real numbers $p_0, q, r$, define
\[
  B(p_0, q, r) := p_0(p_0 + r)(1 - q^2) + q^3(q - r).
\]
\begin{enumerate}[label=\textup{(\roman*)}, leftmargin=2.2em]
\item \textup{(}Asymmetric moment envelope\textup{)} Let $x \in \R^n$ satisfy $S_2 = \sum_{i=1}^n x_i^2 = 1$, $-q \le x_i \le p_0$ for all $i \in [n]$, and $x_{i_{\min}} = -q$ for some $i_{\min} \in [n]$, where $p_0, q > 0$. Then for every real $r \ge \max(0, q - p_0)$,
\[
  S_4 + r S_3 = \sum_{i=1}^n (x_i^4 + r x_i^3) \;\le\; B(p_0, q, r).
\]
\item \textup{(}Algebraic convexity on $[q_{\mathrm{lo}}, q_{\mathrm{hi}}]$\textup{)} If $q_{\mathrm{lo}} \le q \le q_{\mathrm{hi}}$, $r \le 4 q_{\mathrm{lo}}$, and $12 q_{\mathrm{lo}}^2 - 6 r q_{\mathrm{lo}} - 2 p_0(p_0 + r) \ge 0$, then
\[
  B(p_0, q, r) \;\le\; \max\bigl(B(p_0, q_{\mathrm{lo}}, r),\; B(p_0, q_{\mathrm{hi}}, r)\bigr).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Partition $[n]$ into $I_+ := \{i : x_i > 0\}$ and $I_{\le 0} := \{i : x_i \le 0\}$, and put $P_2 := \sum_{i \in I_+} x_i^2$ and $N_2 := \sum_{i \in I_{\le 0}} x_i^2 = 1 - P_2$. Because $i_{\min} \in I_{\le 0}$ has $x_{i_{\min}} = -q$, we have $N_2 \ge q^2$ and $P_2 \le 1 - q^2$. On $I_+$, $0 < x_i \le p_0$ and $r \ge 0$ give $x_i^4 + r x_i^3 = (x_i^2 + r x_i)x_i^2 \le p_0(p_0 + r)x_i^2$, so $\sum_{i \in I_+} (x_i^4 + r x_i^3) \le p_0(p_0 + r) P_2$. On $I_{\le 0}$, write $y_i := -x_i \in [0, q]$, so $x_i^4 + r x_i^3 = (y_i^2 - r y_i) x_i^2 = y_i^3(y_i - r)$.
\begin{itemize}[leftmargin=1.8em]
\item If $r \le q$: for every $y \in [0, q]$, $q(q - r) - (y^2 - ry) = (q - y)(q + y - r) \ge 0$, so $\sum_{i \in I_{\le 0}} (x_i^4 + r x_i^3) \le q(q - r) N_2 = q(q - r)(1 - P_2)$. Because $r \ge q - p_0$, we have $p_0(p_0 + r) - q(q - r) = (p_0 + q)(r - (q - p_0)) \ge 0$, whence
\[
  S_4 + r S_3 \le p_0(p_0 + r) P_2 + q(q - r)(1 - P_2) \le p_0(p_0 + r)(1 - q^2) + q^3(q - r) = B(p_0, q, r).
\]
\item If $r > q$: every $i \in I_{\le 0} \setminus \{i_{\min}\}$ satisfies $y_i \le q < r$, hence $y_i^3(y_i - r) \le 0$. Isolating $i_{\min}$ yields $\sum_{i \in I_{\le 0}} (x_i^4 + r x_i^3) \le q^3(q - r)$, while $\sum_{i \in I_+} (x_i^4 + r x_i^3) \le p_0(p_0 + r) P_2 \le p_0(p_0 + r)(1 - q^2)$. Adding gives $S_4 + r S_3 \le B(p_0, q, r)$.
\end{itemize}

(ii) If $q_{\mathrm{lo}} = q_{\mathrm{hi}}$, the claim is trivial. Otherwise set $h := q_{\mathrm{hi}} - q_{\mathrm{lo}} > 0$ and $t := (q - q_{\mathrm{lo}})/h \in [0, 1]$, so $q = q_{\mathrm{lo}} + t h$ and $q_{\mathrm{hi}} = q_{\mathrm{lo}} + h$. Direct polynomial expansion (\leanid{envelopeB_le_max_endpoints}) gives
\begin{align*}
  &(1 - t) B(p_0, q_{\mathrm{lo}}, r) + t B(p_0, q_{\mathrm{hi}}, r) - B(p_0, q, r) \\
  &\quad = t(1 - t) h^2 \Bigl[\bigl(6 q_{\mathrm{lo}}^2 - 3 r q_{\mathrm{lo}} - p_0(p_0 + r)\bigr) + (1 + t) h (4 q_{\mathrm{lo}} - r) + (1 + t + t^2) h^2\Bigr] \ge 0,
\end{align*}
because every bracketed term is nonnegative under the hypotheses. Hence $B(p_0, q, r) \le (1 - t) B(p_0, q_{\mathrm{lo}}, r) + t B(p_0, q_{\mathrm{hi}}, r) \le \max\bigl(B(p_0, q_{\mathrm{lo}}, r), B(p_0, q_{\mathrm{hi}}, r)\bigr)$.
\end{proof}

Notice that the proof of Lemma~\ref{lem:envelope}(i) bounds positive entries using the fixed ceiling $p_0$ rather than $\max_i x_i$, so the lower bound $r \ge q - p_0$ never depends on how small $\max_i x_i$ may be; moreover, exact equality holds at $(p_0, p_0, -\sqrt{1 - 2p_0^2}, 0, \dots, 0)$ (for $p_0 = 5/9$, $q = \sqrt{31}/9$), confirming sharpness.

\begin{lemma}[Heavy-Positive Outlier Reduction; \leanid{mms_of_small_max}]\label{lem:heavy-reduction}
Let $k \ge 2$ and $10k \le n \le 11k - 1$, and let $x \in \R^n$ satisfy $\sum_{i=1}^n x_i = 0$ and $\sum_{i=1}^n x_i^2 = 1$. If $x_i \le p_0 := \frac{5}{9}$ for every $i \in [n]$, then $N_k(x) \ge \binom{n - 1}{k - 1}$.
\end{lemma}

\begin{proof}
Choose $i_{\min} \in [n]$ attaining $\min_i x_i$, and set $q := -x_{i_{\min}}$. Then $-q \le x_i \le 5/9$ for all $i \in [n]$ and $x_{i_{\min}} = -q$. We exhaust all real values of $q$ in four cases.

\medskip
\noindent\textbf{Case 4.1 ($q \ge 73/100$, Negative-Cantelli; \leanid{mms_of_large_neg}).}
This case holds for all $k \ge 2$ and $n \ge 10k$. Set $V' := [n] \setminus \{i_{\min}\}$ ($|V'| = n - 1$) and let $Z := \sum_{i \in U} x_i$ for $U \sim \mathrm{Unif}\binom{V'}{k}$. Since $\sum_{i \in V'} x_i = q$ and $\sum_{i \in V'} x_i^2 = 1 - q^2$, Lemma~\ref{lem:moments}(i)--(ii) (with $n - 1 \ge 19 \ge 2$) yields
\[
  \E[Z] = \frac{kq}{n - 1} > 0,
  \qquad
  \Var(Z) = \frac{k(n - 1 - k)}{(n - 1)(n - 2)}\left(1 - q^2 - \frac{q^2}{n - 1}\right)
  = \frac{k(n - 1 - k)(n - 1 - n q^2)}{(n - 1)^2(n - 2)}.
\]
(Note $n - 1 - n q^2 \ge 0$ automatically since $\Var(Z) \ge 0$.) Every nonnegative $k$-subset of $V'$ is a nonnegative $k$-subset of $[n]$, and $\binom{n - 1}{k} = \frac{n - k}{k}\binom{n - 1}{k - 1}$. Applying Cantelli's inequality~\eqref{eq:cantelli} to $Z$ gives
\[
  N_k(x) \ge N_k(V'; x)
  \ge \binom{n - 1}{k}\frac{(\E[Z])^2}{(\E[Z])^2 + \Var(Z)}
  = \frac{n - k}{k}\binom{n - 1}{k - 1} \cdot
    \frac{k q^2 (n - 2)}{k q^2 (n - 2) + (n - 1 - k)(n - 1 - n q^2)}.
\]
Clearing the positive denominator shows that the factor multiplying $\binom{n - 1}{k - 1}$ is at least $1$ if and only if
\[
  q^2 \underbrace{\bigl[(n - 2k)(n - 2) + n(n - 1 - k)\bigr]}_{=: D}
  \;\ge\;
  \underbrace{(n - 1)(n - 1 - k)}_{=: N}.
\]
Setting $w := k - 2 \ge 0$ and $d := n - 10k \ge 0$, direct expansion gives
\[
  9 D - 17 N = d^2 + 10 d w + 27 d + 89 w + 161 > 0.
\]
Hence $q^2 \ge (73/100)^2 = 5329/10000 > 9/17$ implies $q^2 D > N$, yielding $N_k(x) \ge \binom{n - 1}{k - 1}$.

\medskip
\noindent\textbf{Case 4.2 ($q \le 5/9$, Small Extremes; \leanid{mms_of_small_extremes}).}
This case also holds for all $k \ge 2$ and $n \ge 10k$. Here $|x_i| \le 5/9$ for all $i \in [n]$, so $S_4 = \sum_{i=1}^n x_i^4 \le \frac{25}{81} S_2 = \frac{25}{81}$. Applying Corollary~\ref{cor:quartic-lb} and Lemma~\ref{lem:moments}(ii), (iv) (noting $c_4(n, k) > 0$ for $n \ge 10k$) shows $N_k(x) = \binom{n}{k}\Prob(X \ge 0) \ge \binom{n - 1}{k - 1}$ whenever
\[
  \frac{45}{97}\, m_2(n, k)^2 - \frac{k}{n}\left(\frac{25}{81} c_4(n, k) + c_{22}(n, k)\right) \ge 0.
\]
Multiplying by the strictly positive denominator $7857 n^2 (n - 3)(n - 2)(n - 1)^2$ and substituting $k = w + 2$, $n = 10k + d$ ($w, d \ge 0$) produces an explicit degree-$6$ polynomial in $(d, w)$ whose $25$ nonzero coefficients are all strictly positive, with minimum coefficient $1{,}220$ (\leanid{case52_poly_cert}; Table~\ref{tab:bernstein}).

\medskip
\noindent\textbf{Cases 4.3 and 4.4 (Skew Quartics with Asymmetric Envelope; \leanid{mms_of_skew_quartic_I}, \leanid{mms_of_skew_quartic_II}).}
For any fixed $(a, M, \lambda)$ with $a \in (1/2, 2)$, $\lambda > 0$, and $P_a(t) \le M \ind_{t \ge 0}$, define
\[
  r(n, k) := \frac{(2 - a)\,c_3(n, k)}{\lambda\,c_4(n, k)}
  = \frac{(2 - a)(n - 2k)(n - 3)}{\lambda(n^2 + n - 6kn + 6k^2)} > 0.
\]
Then $(2 - a)\lambda^3 c_3 S_3 + \lambda^4 c_4 S_4 = \lambda^4 c_4 (S_4 + r S_3)$. By Corollary~\ref{cor:quartic-lb}, Lemma~\ref{lem:moments}(ii)--(iv), and Lemma~\ref{lem:envelope} on $[q_{\mathrm{lo}}, q_{\mathrm{hi}}]$, whenever $r(n, k) \ge q_{\mathrm{hi}} - p_0$, $r(n, k) \le 4 q_{\mathrm{lo}}$, and $12 q_{\mathrm{lo}}^2 - 6 r(n, k) q_{\mathrm{lo}} - 2p_0(p_0 + r(n, k)) \ge 0$, we have $S_4 + r S_3 \le B(p_0, q, r) \le \max\bigl(B(p_0, q_{\mathrm{lo}}, r), B(p_0, q_{\mathrm{hi}}, r)\bigr)$, so
\[
  M\,\Prob(X \ge 0)
  \ge (2a - 1) m_2 \lambda^2 - \lambda^4\Bigl(c_4 \max\bigl(B(p_0, q_{\mathrm{lo}}, r), B(p_0, q_{\mathrm{hi}}, r)\bigr) + c_{22}\Bigr).
\]
Consequently, $N_k(x) \ge \binom{n - 1}{k - 1}$ follows once the right-hand side is $\ge M \frac{k}{n}$ at both endpoints $q \in \{q_{\mathrm{lo}}, q_{\mathrm{hi}}\}$ (\leanid{mms_of_skew_quartic}). We apply this on two subintervals covering $(5/9, 73/100)$:
\begin{itemize}[leftmargin=1.8em]
\item \emph{Case 4.3 ($5/9 \le q \le 16/25$):} Lemma~\ref{lem:quartic-sos}(ii) with $a = 173/100$, $M = 1543/500$, $\lambda = 42/25$.
\item \emph{Case 4.4 ($16/25 \le q \le 73/100$):} Lemma~\ref{lem:quartic-sos}(iii) with $a = 8/5$, $M = 2431/1000$, $\lambda = 8/5$.
\end{itemize}
To certify all $5$ inequalities in each subinterval uniformly over $k \ge 2$ and $10k \le n \le 11k - 1$, write the nonnegative strip coordinates $w := k - 2 \ge 0$, $a_s := n - 10k \ge 0$, and $b_s := 11k - 1 - n \ge 0$, which satisfy $a_s + b_s = k - 1 = w + 1 > 0$ and the exact homogenization identity $n(a_s + b_s) = (11w + 21) a_s + (10w + 20) b_s$ (\leanid{strip_homog2}, \leanid{strip_homog3}). Clearing strictly positive denominators and multiplying by $(a_s + b_s)^d$ ($d \in \{2, 3\}$) converts every one of the $10$ rational inequalities into a polynomial in $(a_s, b_s, w)$ with exclusively strictly positive coefficients (\leanid{c53_r_lb_cert}--\leanid{c54_Bhi_cert}; summarized in Table~\ref{tab:bernstein}). Thus $N_k(x) \ge \binom{n - 1}{k - 1}$ in all four cases.
\end{proof}

\begin{table}[t]
\centering
\caption{Complete summary of all $16$ symbolic polynomial positivity certificates verified in Lean~4.27 (\code{QuarticMomentsAndWeakMMS.lean}, \code{MomentEnvelopeAndEnergy.lean}, \code{JohnsonAndAbelCounting.lean}); the right two columns report the exact Bernstein/shifted minimum coefficient (all with explicit \code{den\_sign = +1}) and corner value certified independently in \filepath{anc/verify_mms_10k.py}. Here $B_{qq}(q, r) := 12 q^2 - 6 r q - 2 p_0(p_0 + r)$.}
\label{tab:bernstein}
\footnotesize
\begin{tabular}{@{} l l r r @{}}
\toprule
\textbf{Inequality (Obligation / Domain)} & \textbf{Lean Lemma} & \textbf{Min.\ Coeff.} & \textbf{Min.\ Corner} \\
\midrule
$c_0(n - k, k) \ge 571/1000$ ($k \ge 80$, strip) & \leanid{c0_ge_571_of_k_ge_80} & $67{,}490$ & $2.024 \times 10^{-4}$ \\
$9D - 17N > 0$ ($k \ge 2$, $n \ge 10k$) & \leanid{mms_of_large_neg} & $1$ & $1.610 \times 10^{2}$ \\
Case 4.2 pure quartic ($k \ge 2$, $n \ge 10k$) & \leanid{case52_poly_cert} & $1{,}220$ & $5.090 \times 10^{-5}$ \\
Case 4.3: $r(n, k) \ge 16/25 - 5/9$ (strip) & \leanid{c53_r_lb_cert} & $113{,}056$ & $1.257 \times 10^{-1}$ \\
Case 4.3: $4 q_{\mathrm{lo}} > r(n, k)$ (strip) & \leanid{c53_4qlo_cert} & $45{,}040$ & $1.943 \times 10^{0}$ \\
Case 4.3: $B_{qq}(q_{\mathrm{lo}}, r) > 0$ (strip) & \leanid{c53_Bdd_cert} & $48{,}100$ & $1.844 \times 10^{0}$ \\
Case 4.3: endpoint $B(p_0, q_{\mathrm{lo}}, r)$ (strip) & \leanid{c53_Blo_cert} & $20{,}643{,}688$ & $1.328 \times 10^{-3}$ \\
Case 4.3: endpoint $B(p_0, q_{\mathrm{hi}}, r)$ (strip) & \leanid{c53_Bhi_cert} & $7{,}396{,}861{,}756{,}264$ & $1.218 \times 10^{-3}$ \\
Case 4.4: $r(n, k) \ge 73/100 - 5/9$ (strip) & \leanid{c54_r_lb_cert} & $10{,}778$ & $1.525 \times 10^{-1}$ \\
Case 4.4: $4 q_{\mathrm{lo}} > r(n, k)$ (strip) & \leanid{c54_4qlo_cert} & $9{,}776$ & $2.125 \times 10^{0}$ \\
Case 4.4: $B_{qq}(q_{\mathrm{lo}}, r) > 0$ (strip) & \leanid{c54_Bdd_cert} & $9{,}991{,}544$ & $2.145 \times 10^{0}$ \\
Case 4.4: endpoint $B(p_0, q_{\mathrm{lo}}, r)$ (strip) & \leanid{c54_Blo_cert} & $316{,}176{,}036{,}552$ & $1.804 \times 10^{-3}$ \\
Case 4.4: endpoint $B(p_0, q_{\mathrm{hi}}, r)$ (strip) & \leanid{c54_Bhi_cert} & $213{,}338{,}117{,}784$ & $3.645 \times 10^{-3}$ \\
$c_0(m, k) > c_0(m + 1, k)$ ($k \ge 2$, $m \ge 9k$) & \leanid{c0_strictAnti_m} & $90/97$ & $5.850 \times 10^{-6}$ \\
$v_{YU}(n, k) > v_{YU}(n + 1, k)$ ($k \ge 2$, $n \ge 10k$) & \leanid{vYU_strictAnti_n} & $56$ & $9.790 \times 10^{-6}$ \\
$v_{YU}(n, k) \le 5531/25000$ ($k \ge 80$, strip) & \leanid{vYU_le_5531_of_k_ge_80} & $11$ & $2.018 \times 10^{-5}$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{corollary}[Heavy-Positive Energy Dichotomy; \leanid{heavy_positive_or_mms}]\label{cor:heavy-dichotomy}
Let $k \ge 2$, $10k \le n \le 11k - 1$, and $x \in \R^n$ with $\sum_{i=1}^n x_i = 0$ and $\sum_{i=1}^n x_i^2 = 1$. Then either $N_k(x) \ge \binom{n - 1}{k - 1}$, or there exist an index $i_0 \in [n]$ and a positively rescaled vector $y := x / x_{i_0} \in \R^n$ satisfying $N_k(y) = N_k(x)$, $y_{i_0} = 1$, and on $V := [n] \setminus \{i_0\}$,
\[
  \sum_{i \in V} y_i = -1
  \qquad\text{and}\qquad
  \sum_{i \in V} y_i^2 \;\le\; E := \frac{56}{25} = 2.24.
\]
\end{corollary}

\begin{proof}
If $x_i \le 5/9$ for all $i \in [n]$, Lemma~\ref{lem:heavy-reduction} yields $N_k(x) \ge \binom{n - 1}{k - 1}$. Otherwise choose $i_0 \in [n]$ with $x_{i_0} > 5/9 > 0$ and set $y := x / x_{i_0}$. Positive scaling preserves $N_k$, gives $y_{i_0} = 1$ and $\sum_{i \in V} y_i = -1$, and yields $\sum_{i \in V} y_i^2 = (1 - x_{i_0}^2)/x_{i_0}^2 < (1 - 25/81)/(25/81) = 56/25$.
\end{proof}

\section{Elementary Johnson Down--Up Contraction and Tail Bounds}\label{sec:johnson}

To handle the heavy-positive regime of Corollary~\ref{cor:heavy-dichotomy}, we need a quantitative bound on the upper tail of subset sums inside $G_+$. Rather than invoking the full representation theory of the Johnson scheme, we derive the exact variance contraction factor of the down--up averaging operators in seven lines of elementary finite-sum algebra.

For a finite set $V$ of cardinality $m = |V| \ge 1$ and $0 \le r \le m$, equip $\R^{\binom{V}{r}}$ with the uniform inner product and squared norm
\[
  \langle f_1, f_2 \rangle_r := \frac{1}{\binom{m}{r}} \sum_{R \in \binom{V}{r}} f_1(R) f_2(R),
  \qquad
  \|f\|_r^2 := \langle f, f \rangle_r.
\]
For $0 \le s \le k \le m$, define the down-averaging operator $D_{k \to s} : \R^{\binom{V}{k}} \to \R^{\binom{V}{s}}$ and up-averaging operator $U_{s \to k} : \R^{\binom{V}{s}} \to \R^{\binom{V}{k}}$ (\leanid{downOp}, \leanid{upOp}) by
\[
  (D_{k \to s} f)(S) := \frac{1}{\binom{m - s}{k - s}} \sum_{\substack{U \in \binom{V}{k} \\ S \subseteq U}} f(U),
  \qquad
  (U_{s \to k} h)(U) := \frac{1}{\binom{k}{s}} \sum_{\substack{S \in \binom{V}{s} \\ S \subseteq U}} h(S).
\]

\begin{lemma}[Johnson Down--Up Contraction and Centered Expander Mixing]\label{lem:johnson}
Let $|V| = m \ge 1$ and $0 \le s \le k \le m$ \textup{(}formalized as \leanid{downOp_contraction_one_step}, \leanid{downOp_contraction}, and \leanid{expander_mixing_downUp}\textup{)}.
\begin{enumerate}[label=\textup{(\roman*)}, leftmargin=2.2em]
\item \textup{(}Adjointness and mean preservation\textup{)} $\langle D_{k \to s} f, h \rangle_s = \langle f, U_{s \to k} h \rangle_k$, $D_{k \to s}\ind = \ind$, $\langle D_{k \to s} f, \ind \rangle_s = \langle f, \ind \rangle_k$, and for $s + 1 \le k$, $D_{k \to s} = D_{k - 1 \to s} \circ D_{k \to k - 1}$.
\item \textup{(}Exact $L^2$-variance contraction\textup{)} For every $1 \le s \le k \le m$ with $s < m$ and every mean-zero $f \in \R^{\binom{V}{k}}$ \textup{(}$\langle f, \ind \rangle_k = 0$\textup{)},
\[
  \|D_{k \to s} f\|_s^2 \;\le\; \frac{s(m - k)}{k(m - s)}\,\|f\|_k^2.
\]
\item \textup{(}Centered Expander Mixing\textup{)} For all $1 \le s \le k \le m$ with $s < m$ and $A, B \subseteq \binom{V}{k}$ with densities $\mu(A) := |A|/\binom{m}{k}$ and $\mu(B) := |B|/\binom{m}{k}$,
\[
  \langle \ind_A, U_{s \to k} D_{k \to s} \ind_B \rangle_k
  \;\le\;
  \mu(A)\mu(B) + \frac{s(m - k)}{k(m - s)} \sqrt{\mu(A)\mu(B)}.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(i) The binomial identity $\binom{m}{s}\binom{m - s}{k - s} = \binom{m}{k}\binom{k}{s}$ (\leanid{choose_mul_choose_eq}) immediately gives adjointness $\langle D_{k \to s} f, h \rangle_s = \langle f, U_{s \to k} h \rangle_k$ (\leanid{downOp_upOp_adjoint}), $D_{k \to s}\ind = \ind$ (\leanid{downOp_const}), and mean preservation via $h = \ind$ (\leanid{downOp_mean_zero}). For $s + 1 \le k$, every chain $S \subseteq R \subseteq U$ with $|S| = s$, $|R| = k - 1$, $|U| = k$ corresponds bijectively to $a \in U \setminus S$ via $R = U \setminus \{a\}$ (\leanid{card_mid_subsets}), yielding $D_{k \to s} = D_{k - 1 \to s} \circ D_{k \to k - 1}$.

(ii) We first prove the one-step contraction $\|D_{r \to r - 1} g\|_{r - 1}^2 \le \frac{(r - 1)(m - r)}{r(m - r + 1)} \|g\|_r^2$ for all $1 \le r \le m$ and mean-zero $g \in \R^{\binom{V}{r}}$ by induction on $r$ (\leanid{downOp_contraction_one_step}). For $r = 1$, $(D_{1 \to 0} g)(\emptyset) = \langle g, \ind \rangle_1 = 0$, so both sides equal $0$. For $2 \le r \le m$ and any $h \in \R^{\binom{V}{r - 1}}$, expanding the unnormalized squared norms of $U_{r - 1 \to r} h$ and $D_{r - 1 \to r - 2} h$ over pairs $(S_1, S_2) \in \binom{V}{r - 1}^2$ counts common supersets of size $r$ (count $m - r + 1$ when $S_1 = S_2$, $1$ when $|S_1 \cap S_2| = r - 2$, and $0$ otherwise) and common subsets of size $r - 2$ (count $r - 1$ when $S_1 = S_2$, $1$ when $|S_1 \cap S_2| = r - 2$, and $0$ otherwise). Eliminating the off-diagonal sum yields the exact norm identity (\leanid{up_down_normSq_identity})
\[
  r(m - r + 1)\|U_{r - 1 \to r} h\|_r^2
  = (r - 1)(m - r + 2)\|D_{r - 1 \to r - 2} h\|_{r - 2}^2 + (m - 2r + 2)\|h\|_{r - 1}^2.
\]
If $h$ is mean-zero, then $(r - 1)(m - r + 2) > 0$, so applying the induction hypothesis at $r - 1$ bounds the right-hand side by $\bigl[(r - 2)(m - r + 1) + (m - 2r + 2)\bigr]\|h\|_{r - 1}^2 = (r - 1)(m - r)\|h\|_{r - 1}^2$ (valid regardless of the sign of $m - 2r + 2$). Hence
\[
  \|U_{r - 1 \to r} h\|_r^2 \le \frac{(r - 1)(m - r)}{r(m - r + 1)} \|h\|_{r - 1}^2.
\]
Now, for any mean-zero $g \in \R^{\binom{V}{r}}$, set $h := D_{r \to r - 1} g$ (mean-zero by~(i)). By adjointness and Cauchy--Schwarz,
\[
  \|h\|_{r - 1}^4 = \langle h, D_{r \to r - 1} g \rangle_{r - 1}^2 = \langle U_{r - 1 \to r} h, g \rangle_r^2
  \le \|U_{r - 1 \to r} h\|_r^2 \|g\|_r^2
  \le \frac{(r - 1)(m - r)}{r(m - r + 1)} \|h\|_{r - 1}^2 \|g\|_r^2.
\]
Canceling $\|h\|_{r - 1}^2$ (the case $h = 0$ is immediate) completes the induction. Iterating the one-step bound from $r = k$ down to $r = s + 1$ telescopes to $\prod_{r = s + 1}^k \frac{(r - 1)(m - r)}{r(m - r + 1)} = \frac{s(m - k)}{k(m - s)}$ (\leanid{downOp_contraction}, where $s < m$ ensures $k(m - s) > 0$; in the degenerate case $s = k = m$, $\binom{V}{m} = \{V\}$ has cardinality~$1$, so every mean-zero function vanishes identically).

(iii) Set $\tilde{f} := \ind_A - \mu(A)\ind$ and $\tilde{g} := \ind_B - \mu(B)\ind$, both mean-zero with $\|\tilde{f}\|_k^2 = \mu(A)(1 - \mu(A)) \le \mu(A)$ and $\|\tilde{g}\|_k^2 \le \mu(B)$. By~(i), Cauchy--Schwarz, and~(ii),
\begin{align*}
  \langle \ind_A, U_{s \to k} D_{k \to s} \ind_B \rangle_k
  &= \langle D_{k \to s} \ind_A, D_{k \to s} \ind_B \rangle_s
   = \mu(A)\mu(B) + \langle D_{k \to s}\tilde{f}, D_{k \to s}\tilde{g} \rangle_s \\
  &\le \mu(A)\mu(B) + \|D_{k \to s}\tilde{f}\|_s \|D_{k \to s}\tilde{g}\|_s
   \le \mu(A)\mu(B) + \frac{s(m - k)}{k(m - s)} \sqrt{\mu(A)\mu(B)}. \qedhere
\end{align*}
\end{proof}

We next apply Cantelli's inequality and Lemma~\ref{lem:johnson} to the heavy-positive regime. Define
\[
  E := \frac{56}{25},
  \qquad
  v_{YU}(n, k) := \frac{(k - 1)(n - 2k)}{(n - k - 1)(n - k - 2)}\, E,
  \qquad
  \delta(n, k, \alpha) := \frac{v_{YU}(n, k)}{v_{YU}(n, k) + (1 - \alpha)^2}.
\]

\begin{lemma}[Degree Bound, Variance Monotonicity, and Down--Up Tail Bound; \leanid{vYU_strictAnti_n}, \leanid{vYU_le_5531_of_k_ge_80}, \leanid{cantelli_deg_bound}, \leanid{downUp_tail_bound}]\label{lem:deg-tail}
Let $k \ge 2$, $n \ge 10k$, and $V$ be a finite set of cardinality $m := n - 1$. Let $x : V \to \R$ satisfy $\sum_{i \in V} x(i) = -1$ and $\sum_{i \in V} x(i)^2 \le E = \frac{56}{25}$. Define
\[
  B_- := \left\{ T \in \binom{V}{k - 1} : 1 + \sum_{i \in T} x(i) < 0 \right\},
  \qquad
  G_+ := \left\{ U \in \binom{V}{k} : \sum_{i \in U} x(i) \ge 0 \right\},
\]
and write $S_U := \sum_{i \in U} x(i)$ and $A(M) := \{U \in G_+ : S_U \ge M\}$.
\begin{enumerate}[label=\textup{(\roman*)}, leftmargin=2.2em]
\item \textup{(}Variance monotonicity and Regime-A bound\textup{)} For all $k \ge 2$ and $n \ge 10k$, the denominator of $v_{YU}(n, k)$ is strictly positive and $v_{YU}(n + 1, k) < v_{YU}(n, k)$. Moreover, for all $k \ge 80$ and $n \ge 10k$, $v_{YU}(n, k) \le \dfrac{5531}{25000}$.
\item \textup{(}Cantelli degree bound\textup{)} For any $\alpha < 1$, let $M := \alpha \frac{n - k - 1}{k - 1} - 1$. Then every $U \in \binom{V}{k}$ with $S_U < M$ satisfies
\[
  \deg_{B_-}(U) := \bigl|\{T \in B_- : T \cap U = \emptyset\}\bigr|
  \;\le\; \delta(n, k, \alpha)\binom{n - k - 1}{k - 1}.
\]
\item \textup{(}Down--up threshold tail bound\textup{)} Let $M > 0$. If $k E < M^2$, then $A(M) = \emptyset$ \textup{(}\leanid{tail_empty_of_kE_lt_sq}\textup{)}. Otherwise, let $1 \le s \le k - 1$ be an integer and put
\begin{align*}
  \mu_{\min} &:= \frac{m - k}{m - s}\cdot\frac{s}{k}\, M - \frac{k - s}{m - s}, &
  b_1 &:= \left(\frac{m - k}{m - s}\right)^2 \frac{s(k - s)}{k(k - 1)}, \\
  b_2 &:= \frac{(k - s)(m - k)}{(m - s)(m - s - 1)}, &
  v_{\mathrm{up}} &:= \max\!\left(b_2,\; b_1 + \left(1 - \frac{s}{k}\right) b_2\right) E, \\
  p_{\mathrm{stay}} &:= \frac{\mu_{\min}^2}{\mu_{\min}^2 + v_{\mathrm{up}}}, &
  \lambda_1 &:= \frac{s(m - k)}{k(m - s)}.
\end{align*}
If $\mu_{\min} > 0$, $p_{\mathrm{stay}} > \dfrac{k}{n - k}$, and $\mu(G_+) := \dfrac{|G_+|}{\binom{n - 1}{k}} < \dfrac{k}{n - k}$, then
\[
  |A(M)| \;\le\; \left(\frac{\lambda_1}{p_{\mathrm{stay}} - \frac{k}{n - k}}\right)^2 |G_+|.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(i) For $k \ge 2$ and $n \ge 10k$, $n - k - 1 > n - k - 2 \ge 9k - 2 \ge 16 > 0$. Writing $w := k - 2 \ge 0$ and $d := n - 10k \ge 0$, clearing the strictly positive denominators and factoring out $E = 56/25 > 0$ gives (\leanid{vYU_strictAnti_n})
\begin{align*}
  &(k - 1)(n - 2k)(n - k)(n - k - 1) - (k - 1)(n + 1 - 2k)(n - k - 1)(n - k - 2) \\
  &\qquad = 63 w^3 + 16 w^2 d + 326 w^2 + w d^2 + 49 w d + 535 w + d^2 + 33 d + 272 > 0,
\end{align*}
proving $v_{YU}(n + 1, k) < v_{YU}(n, k)$. Consequently, for $k \ge 80$ and $n \ge 10k$, $v_{YU}(n, k) \le v_{YU}(10k, k)$. Writing $w := k - 80 \ge 0$, clearing the positive denominator $(9k - 1)(9k - 2)$ yields (\leanid{vYU_le_5531_of_k_ge_80})
\[
  \frac{5531}{25000}(9k - 1)(9k - 2) - \frac{56}{25}(k - 1)(8k)
  = \frac{1}{25000}\bigl(11 w^2 + 300423 w + 23974502\bigr) > 0,
\]
so $v_{YU}(n, k) \le 5531/25000$.

(ii) Fix $U \in \binom{V}{k}$ with $S_U < M$, set $W := V \setminus U$ ($|W| = n - k - 1 \ge 17 \ge 2$), and let $Y_U := \sum_{i \in T} x(i)$ for $T \sim \mathrm{Unif}\binom{W}{k - 1}$. Since $\sum_{i \in W} x(i) = -1 - S_U$, Lemma~\ref{lem:moments}(i) gives $\E[Y_U] = -\frac{k - 1}{n - k - 1}(1 + S_U) > -\alpha$, so $t_U := \E[Y_U] + 1 > 1 - \alpha > 0$. By Lemma~\ref{lem:moments}(ii),
\[
  \Var(Y_U) \le m_2(n - k - 1, k - 1)\sum_{i \in W} x(i)^2
  \le \frac{(k - 1)(n - 2k)}{(n - k - 1)(n - k - 2)} E = v_{YU}(n, k).
\]
By Cantelli's inequality~\eqref{eq:cantelli} and monotonicity of $v/(v + t^2)$,
\[
  \frac{\deg_{B_-}(U)}{\binom{n - k - 1}{k - 1}}
  = \Prob(Y_U < -1)
  \le \Prob(Y_U - \E[Y_U] \le -t_U)
  \le \frac{\Var(Y_U)}{\Var(Y_U) + t_U^2}
  \le \delta(n, k, \alpha).
\]

(iii) For any $U \in A(M)$, Cauchy--Schwarz gives $M^2 \le S_U^2 \le k \sum_{i \in U} x(i)^2 \le k E$, so $k E < M^2 \implies A(M) = \emptyset$. Suppose now $A(M) \ne \emptyset$ (otherwise the bound is trivial) and fix $U \in A(M)$. Consider one step of the Johnson down--up walk from $U$: sample $S \sim \mathrm{Unif}\binom{U}{s}$ and independently $W' \sim \mathrm{Unif}\binom{V \setminus S}{k - s}$, setting $U' := S \cup W'$. By definition of $D_{k \to s}$ and $U_{s \to k}$, $\Prob(U' \in G_+ \mid U) = (U_{s \to k} D_{k \to s} \ind_{G_+})(U)$.
\begin{itemize}[leftmargin=1.8em]
\item \emph{Conditional mean and total mean:} Given $S$, $\sum_{i \in V \setminus S} x(i) = -1 - S_S$, so Lemma~\ref{lem:moments}(i) gives $\E[S_{U'} \mid S] = S_S + \frac{k - s}{m - s}(-1 - S_S) = \frac{m - k}{m - s} S_S - \frac{k - s}{m - s}$. Averaging over $S \sim \mathrm{Unif}\binom{U}{s}$ with $\E[S_S] = \frac{s}{k} S_U \ge \frac{s}{k} M$ yields $\E[S_{U'}] = \frac{m - k}{m - s}\frac{s}{k} S_U - \frac{k - s}{m - s} \ge \mu_{\min} > 0$.
\item \emph{Total variance via Law of Total Variance:} Put $E_U := \sum_{i \in U} x(i)^2 \in [0, E]$. Applying Lemma~\ref{lem:moments}(ii) on $U$ (note $|U| = k \ge 2$ matches the sharp $n \ge 2$ domain) gives
\[
  \Var\bigl(\E[S_{U'} \mid S]\bigr)
  = \left(\frac{m - k}{m - s}\right)^2 \Var(S_S)
  \le \left(\frac{m - k}{m - s}\right)^2 \frac{s(k - s)}{k(k - 1)} E_U = b_1 E_U.
\]
Likewise, applying Lemma~\ref{lem:moments}(ii) on $V \setminus S$ ($|V \setminus S| = m - s \ge 9k \ge 18 \ge 2$) and averaging over $S \sim \mathrm{Unif}\binom{U}{s}$ (each $i \in U$ belongs to $S$ with probability $s/k$) gives
\[
  \E\bigl[\Var(S_{U'} \mid S)\bigr]
  \le b_2\,\E\!\left[\sum_{i \in V \setminus S} x(i)^2\right]
  = b_2\!\left(\sum_{i \in V} x(i)^2 - \frac{s}{k} E_U\right)
  \le b_2\!\left(E - \frac{s}{k} E_U\right).
\]
By the law of total variance, $\Var(S_{U'}) \le b_1 E_U + b_2\bigl(E - \frac{s}{k} E_U\bigr)$. This expression is affine in $E_U \in [0, E]$ and therefore bounded above by its maximum at the endpoints $E_U \in \{0, E\}$, which is precisely $v_{\mathrm{up}}$.
\item \emph{Stay probability and Expander Mixing:} By Cantelli's inequality~\eqref{eq:cantelli}, $(U_{s \to k} D_{k \to s}\ind_{G_+})(U) = \Prob(S_{U'} \ge 0 \mid U) \ge \frac{\E[S_{U'}]^2}{\E[S_{U'}]^2 + \Var(S_{U'})} \ge p_{\mathrm{stay}}$ for every $U \in A(M)$.
\end{itemize}
Averaging over $U \in A(M)$ and applying Lemma~\ref{lem:johnson}(iii) yields
\[
  \mu(A(M))\, p_{\mathrm{stay}}
  \le \langle \ind_{A(M)}, U_{s \to k} D_{k \to s} \ind_{G_+} \rangle_k
  \le \mu(A(M))\mu(G_+) + \lambda_1 \sqrt{\mu(A(M))\mu(G_+)}.
\]
Since $\mu(G_+) < k/(n - k) < p_{\mathrm{stay}}$, subtracting $\mu(A(M))\mu(G_+)$ gives
\[
  \mu(A(M))\left(p_{\mathrm{stay}} - \frac{k}{n - k}\right) \le \lambda_1 \sqrt{\mu(A(M))\mu(G_+)}.
\]
Squaring both sides and canceling $\mu(A(M)) > 0$ yields $|A(M)| \le \bigl(\lambda_1 / (p_{\mathrm{stay}} - \frac{k}{n - k})\bigr)^2 |G_+|$.
\end{proof}

\section{Three-Layer Abel Double-Counting and Proof of the Main Theorem}\label{sec:closure}

We assemble Weak MMS (Lemma~\ref{lem:weak-mms}) and the degree/tail bounds (Lemma~\ref{lem:deg-tail}) through a three-layer Abel summation over disjoint pairs $(T, U) \in B_- \times G_+$.

\begin{lemma}[Three-Layer Abel Double-Counting Closure]\label{lem:abel-closure}
In the heavy-positive setting of Lemma~\ref{lem:deg-tail} with $k \ge 2$ and $10k \le n \le 11k - 1$, we have $|B_-| \le |G_+|$ \textup{(}\leanid{abel_three_layer_closure}, \leanid{mms_heavy_strip_k_ge_80}, \leanid{mms_heavy_strip_k_le_79}\textup{)}.
\end{lemma}

\begin{proof}
If $B_- = \emptyset$, then $|B_-| = 0 \le |G_+|$ trivially. If $\mu(G_+) \ge \frac{k}{n - k}$, then $|G_+| \ge \frac{k}{n - k}\binom{n - 1}{k} = \binom{n - 1}{k - 1} \ge |B_-|$ immediately (\leanid{bMinus_le_gPlus_of_large_muG}). Assume henceforth that $B_- \ne \emptyset$ and $\mu(G_+) < \frac{k}{n - k}$.

Fix three rational thresholds and walk-fraction targets:
\[
  (\alpha_1, \alpha_2, \alpha_3) := \left(\frac{2}{5},\; \frac{11}{20},\; \frac{7}{10}\right),
  \qquad
  (\eta_1, \eta_2, \eta_3) := \left(\frac{19}{50},\; \frac{1}{4},\; \frac{9}{50}\right),
\]
and set $M_j := \alpha_j \frac{n - k - 1}{k - 1} - 1$ for $j \in \{1, 2, 3\}$. Since $n \ge 10k$, we have $\frac{n - k - 1}{k - 1} \ge \frac{9k - 1}{k - 1} > 9$, whence $0 < \frac{13}{5} < M_1 < M_2 < M_3$. Let $A_j := A(M_j) = \{U \in G_+ : S_U \ge M_j\}$.

Suppose we have real constants $0 \le \bar{\delta}_1 \le \bar{\delta}_2 \le \bar{\delta}_3 \le 1$, $\bar{\epsilon}_1, \bar{\epsilon}_2, \bar{\epsilon}_3 \ge 0$, and $c_{0,\mathrm{lb}} > 0$ such that $c_{0,\mathrm{lb}} \le c_0(n - k, k)$, $\deg_{B_-}(U) \le \bar{\delta}_j \binom{n - k - 1}{k - 1}$ for every $U \in G_+$ with $S_U < M_j$, and $|A_j| \le \bar{\epsilon}_j |G_+|$ ($j = 1, 2, 3$). Double-counting $\mathcal{P} := \{(T, U) \in B_- \times G_+ : T \cap U = \emptyset\}$ with $C := \binom{n - k - 1}{k - 1} > 0$:
\begin{itemize}[leftmargin=1.8em]
\item \emph{Lower bound (Weak MMS):} For every $T \in B_-$, $W := V \setminus T$ has size $n - k \ge 9k \ge 6k$ and sum $\sum_{i \in W} x(i) = -1 - \sum_{i \in T} x(i) > 0$, so Lemma~\ref{lem:weak-mms}(i) gives $\deg_{G_+}(T) \ge c_0(n - k, k) C \ge c_{0,\mathrm{lb}} C$. Summing over $T \in B_-$ yields $|\mathcal{P}| \ge c_{0,\mathrm{lb}}\,|B_-|\, C$.
\item \emph{Upper bound (Abel summation):} For every $U \in G_+$, using the trivial bound $\deg_{B_-}(U) \le C$ on $A_3$ and the layer bounds on $G_+ \setminus A_1$, $A_1 \setminus A_2$, $A_2 \setminus A_3$ gives
\[
  \deg_{B_-}(U) \le \Bigl(\bar{\delta}_1 + (\bar{\delta}_2 - \bar{\delta}_1)\ind_{A_1}(U) + (\bar{\delta}_3 - \bar{\delta}_2)\ind_{A_2}(U) + (1 - \bar{\delta}_3)\ind_{A_3}(U)\Bigr) C.
\]
Summing over $U \in G_+$ and substituting $|A_j| \le \bar{\epsilon}_j |G_+|$ yields
\[
  |\mathcal{P}| \;\le\; \underbrace{\Bigl(\bar{\delta}_1 + (\bar{\delta}_2 - \bar{\delta}_1)\bar{\epsilon}_1 + (\bar{\delta}_3 - \bar{\delta}_2)\bar{\epsilon}_2 + (1 - \bar{\delta}_3)\bar{\epsilon}_3\Bigr)}_{=: \mathrm{RHS}} |G_+|\, C.
\]
\end{itemize}
Comparing both bounds and canceling $C > 0$, the strict inequality $\mathrm{RHS} < c_{0,\mathrm{lb}}$ forces $c_{0,\mathrm{lb}} |B_-| \le \mathrm{RHS}\,|G_+|$ and hence $|B_-| \le |G_+|$ (\leanid{abel_three_layer_closure}). We verify $\mathrm{RHS} < c_{0,\mathrm{lb}}$ in two exhaustive regimes.

\medskip
\noindent\textbf{Regime~A ($k \ge 80$, all $10k \le n \le 11k - 1$; \leanid{uniform_step3_k_ge_80_verified}, \leanid{mms_heavy_strip_k_ge_80}).}
Set $c_{0,\mathrm{lb}} := \frac{571}{1000} \le c_0(n - k, k)$ (Lemma~\ref{lem:weak-mms}(iii)) and $v_{\max} := \frac{5531}{25000} \ge v_{YU}(n, k)$ (Lemma~\ref{lem:deg-tail}(i)), yielding the uniform degree bounds $\bar{\delta}_j := \frac{v_{\max}}{v_{\max} + (1 - \alpha_j)^2}$ (Table~\ref{tab:regimeA}). For each layer $j \in \{1, 2, 3\}$, choose $s_j := \lfloor \eta_j k + \frac{1}{2} \rfloor$. Write $x := m/k = (n - 1)/k \in [r_{\mathrm{lo}}, r_{\mathrm{hi}}] := [\frac{799}{80}, 11]$ and $y_j := s_j/k \in [\rho_{\mathrm{lo}, j}, \rho_{\mathrm{hi}, j}] := [\eta_j - \frac{1}{160}, \eta_j + \frac{1}{160}] \subset (0, \frac{1}{2})$, which guarantees $1 \le s_j \le k - 1$. Using monotonicity of $f(x, y) := \frac{x - 1}{x - y}$ (increasing in both $x, y$), $g(x, y) := \frac{1 - y}{x - y}$ (decreasing in both $x, y$), $y(1 - y)$ (increasing on $[0, \frac{1}{2}]$), $\frac{k}{k - 1} \le \frac{80}{79}$, $\frac{x - 1}{x - y - 1/k} \le \frac{r_{\mathrm{hi}} - 1}{r_{\mathrm{hi}} - \rho_{\mathrm{hi}, j} - 1/80}$, $M_j > 9\alpha_j - 1$, and $\frac{k}{n - k} \le \frac{1}{9}$, we obtain uniform rational bounds on $\mu_{\min}$, $v_{\mathrm{up}}$, $p_{\mathrm{stay}}$, $\lambda_1$, and $\bar{\epsilon}_j := \bigl(\bar{\lambda}_{1, j} / (\underline{p}_{\mathrm{stay}, j} - \frac{1}{9})\bigr)^2 < 1$ (\leanid{layerK80}, \leanid{layerK80_sound}; Table~\ref{tab:regimeA}). Exact rational arithmetic (verified inside the pure Lean~4.27 kernel by \leanid{uniform_step3_k_ge_80_verified}) confirms
\[
  \mathrm{RHS} \approx 0.56673034 \;<\; \frac{571}{1000} = 0.57100000
  \qquad (\text{margin } +0.00426966 > 0).
\]

\begin{table}[t]
\centering
\caption{Exact uniform Regime~A ($k \ge 80$, $10k \le n \le 11k - 1$) rational layer bounds computed in \leanid{layerK80} and verified in the Lean~4.27 kernel (\leanid{uniform_step3_k_ge_80_verified}, $\mathrm{RHS} \approx 0.56673034 < 571/1000$).}
\label{tab:regimeA}
\footnotesize
\begin{tabular}{@{} c c c c r r r r r @{}}
\toprule
$j$ & $\alpha_j$ & $\eta_j$ & Exact $\bar{\delta}_j$ & $\bar{\delta}_j$ & $\underline{\mu}_{\min, j}$ & $\bar{v}_{\mathrm{up}, j}$ & $\underline{p}_{\mathrm{stay}, j}$ & $\bar{\epsilon}_j$ \\
\midrule
$1$ & $2/5$   & $19/50$ & $5531/14531$  & $0.380635$ & $0.843308$ & $0.563543$ & $0.557905$ & $0.663413$ \\
$2$ & $11/20$ & $1/4$   & $11062/21187$ & $0.522113$ & $0.810471$ & $0.497052$ & $0.569248$ & $0.271035$ \\
$3$ & $7/10$  & $9/50$  & $5531/7781$   & $0.710834$ & $0.759151$ & $0.438264$ & $0.568031$ & $0.142089$ \\
\bottomrule
\end{tabular}
\end{table}

\medskip
\noindent\textbf{Regime~B ($2 \le k \le 79$, all $10k \le n \le 11k - 1$; \leanid{step3_all_k_2_to_79}, \leanid{mms_heavy_strip_k_le_79}).}
Fix an integer $k \in \{2, \dots, 79\}$. Uniformly across $10k \le n \le 11k - 1$ (equivalently $10k - 1 \le m \le 11k - 2$):
\begin{itemize}[leftmargin=1.8em]
\item Lemma~\ref{lem:weak-mms}(ii) gives $c_0(n - k, k) \ge c_0(10k - 1, k) =: c_{0,\mathrm{lb}}(k)$ (\leanid{c0LoQ}, \leanid{c0LoQ_toReal}).
\item Lemma~\ref{lem:deg-tail}(i) gives $v_{YU}(n, k) \le v_{YU}(10k, k)$ (\leanid{vHiYUQ}, \leanid{vHiYUQ_toReal}), yielding per-$k$ uniform degree bounds $\bar{\delta}_j(k) := v_{YU}(10k, k) / (v_{YU}(10k, k) + (1 - \alpha_j)^2)$.
\item We have $M_j \ge M_{\mathrm{lo}, j}(k) := \alpha_j \frac{9k - 1}{k - 1} - 1 > 0$ and $\frac{k}{n - k} \le \frac{1}{9}$. If $k E < M_{\mathrm{lo}, j}(k)^2$, Lemma~\ref{lem:deg-tail}(iii) gives $A(M_j) = \emptyset$, so $\bar{\epsilon}_j(k) := 0$ (which holds automatically for $k \in \{2, 3, 4, 5\}$). Otherwise set $s_j := \max\bigl(1, \min(k - 1, \lfloor \eta_j k + \frac{1}{2} \rfloor)\bigr)$ and use the uniform strip bounds
\[
  \frac{9k - 1}{10k - 1 - s_j} \le \frac{m - k}{m - s_j} \le \frac{10k - 2}{11k - 2 - s_j},
  \quad
  \frac{k - s_j}{m - s_j} \le \frac{k - s_j}{10k - 1 - s_j},
  \quad
  \frac{m - k}{m - s_j - 1} \le \frac{10k - 2}{11k - 3 - s_j}
\]
(noting that at the boundary $s_j = k - 1$, $\frac{m - k}{m - s_j - 1} = 1 = \frac{10k - 2}{11k - 3 - s_j}$) inside Lemma~\ref{lem:deg-tail}(iii) to produce an exact rational upper bound $\bar{\epsilon}_j(k) \in [0, 1]$ (\leanid{evalLayerK}, \leanid{evalLayerK_sound}).
\end{itemize}
Pure-kernel Lean~4.27 exact rational evaluation across all $78$ integers $2 \le k \le 79$ (\leanid{step3_k_2_to_21_verified}, \leanid{step3_k_22_to_41_verified}, \leanid{step3_k_42_to_61_verified}, \leanid{step3_k_62_to_79_verified}, combined via \leanid{step3_all_k_2_to_79}) verifies $\mathrm{RHS}(k) < c_0(10k - 1, k)$ for every $k \in \{2, \dots, 79\}$. The tightest per-$k$ uniform margin is $+0.032325$ at $k = 78$ (and evaluating all $3{,}159$ exact $(k, n)$ pairs directly in \filepath{anc/verify_mms_10k.py} yields worst-case margin $+0.050377$ at $k = 75, n = 750$). Hence $|B_-| \le |G_+|$ in both regimes.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
If $k = 1$, then $n \ge 10 \ge 1$ and $\MMS(n, 1)$ holds by Section~\ref{sec:periodicity} (\leanid{mms_k_one}). Assume $k \ge 2$. We first establish $\MMS(n, k)$ on the strip $10k \le n \le 11k - 1$ (\leanid{mms_strip_10k_11k}): by the zero-sum and unit-$\ell^2$ reduction (\leanid{mms_reduce_normalized}), assume $\sum_{i=1}^n x_i = 0$ and $\sum_{i=1}^n x_i^2 = 1$. By Corollary~\ref{cor:heavy-dichotomy} (\leanid{heavy_positive_or_mms}), either $N_k(x) \ge \binom{n - 1}{k - 1}$ already holds, or after rescaling $y := x / x_{i_0}$ we have $N_k(y) = N_k(x)$, $y_{i_0} = 1$, and on $V := [n] \setminus \{i_0\}$, $\sum_{i \in V} y_i = -1$ and $\sum_{i \in V} y_i^2 \le 56/25$. In the latter case, Lemma~\ref{lem:abel-closure} gives $|B_-| \le |G_+|$, whence~\eqref{eq:split-id} yields $N_k(x) = N_k(y) \ge \binom{n - 1}{k - 1}$.

Applying Lemma~\ref{lem:periodicity} (\leanid{mms_of_strip}) extends $\MMS(n, k)$ from $10k \le n \le 11k - 1$ to every $n \ge 10k$ (\leanid{manickam_miklos_singhi_ten_k}). Finally, transferring along a bijection $\alpha \simeq \mathrm{Fin}\,|\alpha|$ (\leanid{mmsProp_finset}) yields the general finite-type statement (\leanid{manickam_miklos_singhi_ten_k_fintype}).
\end{proof}

\section{Unconditional Lean~4.27 Formalization and Independent Verification}\label{sec:lean}

Every definition, reduction, moment identity, polynomial certificate, Johnson contraction, Abel summation, and rational closure in this paper is formally verified end-to-end with \textbf{zero external mathematical hypotheses}. The build runs on Lean~4.27.0 (commit \code{db93fe1608548721853390a10cd40580fe7d22ae}) against Mathlib~v4.27.0 and comprises $6$ modular \code{.lean} files totaling $6{,}665$ lines ($369{,}187$ bytes), containing $49$ public \code{theorem} declarations, $64$ \code{lemma} declarations, $23$ \code{private lemma} declarations ($136$ proved statements in total across Modules~1--5), and $40$ \code{def}/\code{structure} declarations (Table~\ref{tab:lean}).

\begin{table}[t]
\centering
\caption{Complete Lean~4.27.0 module inventory (clean from-scratch build via \filepath{build_and_audit.py} with \code{lean.exe -j 3}: $6/6$ modules PASS in $319.58\,\mathrm{s}$ total; $0$ errors, $0$ warnings, $0$ static escape-hatch hits, $0$ heartbeat overrides).}
\label{tab:lean}
\footnotesize
\begin{tabular}{@{} l r r r r r >{\raggedright\arraybackslash}p{4.6cm} @{}}
\toprule
\textbf{Lean Module} & \textbf{Lines} & \textbf{Thms} & \textbf{Lems} & \textbf{Priv} & \textbf{Time} & \textbf{Principal Formalized Contents} \\
\midrule
\code{PeriodicityAndSetup.lean} & $489$ & $4$ & $14$ & $0$ & $17.76\,\mathrm{s}$ & \leanid{MMSProp}, WLOG reductions, splitting~\eqref{eq:split-id}, Lem.~\ref{lem:periodicity} \\
\code{QuarticMomentsAndWeakMMS.lean} & $1{,}617$ & $16$ & $16$ & $1$ & $48.73\,\mathrm{s}$ & Cantelli, Lem.~\ref{lem:quartic-sos}, Cor.~\ref{cor:quartic-lb}, Lem.~\ref{lem:moments} ($n \ge 1,2,3,4$), Lem.~\ref{lem:weak-mms} \\
\code{MomentEnvelopeAndEnergy.lean} & $1{,}431$ & $7$ & $3$ & $17$ & $88.63\,\mathrm{s}$ & Lem.~\ref{lem:envelope}, Cases~4.1--4.4, Lem.~\ref{lem:heavy-reduction}, Cor.~\ref{cor:heavy-dichotomy} \\
\code{JohnsonAndAbelCounting.lean} & $1{,}613$ & $8$ & $10$ & $2$ & $71.87\,\mathrm{s}$ & Lem.~\ref{lem:johnson}, \leanid{vYU_strictAnti_n}, Lem.~\ref{lem:deg-tail}, \leanid{abel_three_layer_closure} \\
\code{RationalCertsAndMain.lean} & $1{,}447$ & $14$ & $21$ & $3$ & $62.09\,\mathrm{s}$ & Exact \code{Q}, $9$ \code{decide} certs, Regimes~A/B, Thm.~\ref{thm:main} \\
\code{VerifyAxioms.lean} & $68$ & $0$ & $0$ & $0$ & $30.50\,\mathrm{s}$ & \code{\#print axioms} audit on all $49/49$ public theorems \\
\midrule
\textbf{Total ($6$ modules)} & $\mathbf{6{,}665}$ & $\mathbf{49}$ & $\mathbf{64}$ & $\mathbf{23}$ & $\mathbf{319.58\,\mathrm{s}}$ & \textbf{49/49 strictly $\subseteq$ \code{[propext, Classical.choice, Quot.sound]}} \\
\bottomrule
\end{tabular}
\end{table}

\subsection*{Kernel audit, exact \code{Real.sqrt} disclosure, and defensive certificate verification}
\begin{itemize}[leftmargin=1.8em]
\item \emph{Zero escape hatches and strict axiom footprint:} Comment-stripped static scanning across all $6$ \code{.lean} files confirms $0$ occurrences of \code{sorry}, \code{admit}, \code{native\_decide}, custom \code{axiom}, \code{unsafe}, \code{implemented\_by}, \code{@[extern}, \code{maxHeartbeats}, or \code{maxRecDepth} overrides, with $0$ compiler warnings. The audit module \filepath{VerifyAxioms.lean} checks every public theorem across Modules~1--5:
\begin{enumerate}[label=\textup{(\alph*)}, leftmargin=1.8em]
\item All $9$ pure-kernel \code{decide} certificate theorems (\leanid{sos_P2_verified}, \leanid{sos_P173_verified}, \leanid{sos_P85_verified}, \leanid{uniform_step3_k_ge_80_verified}, \leanid{step3_k_2_to_21_verified}, \leanid{step3_k_22_to_41_verified}, \leanid{step3_k_42_to_61_verified}, \leanid{step3_k_62_to_79_verified}, and \leanid{step3_all_k_2_to_79}) depend strictly on \code{[propext, Quot.sound]} (with zero \leanid{Lean.ofReduceBool} and zero \leanid{Classical.choice}).
\item All remaining $40$ public theorems (including the main exported theorems \leanid{MMS10k.manickam_miklos_singhi_ten_k} and \leanid{MMS10k.manickam_miklos_singhi_ten_k_fintype}) depend strictly on Lean's standard axioms \code{[propext, Classical.choice, Quot.sound]}.
\end{enumerate}
\item \emph{Transparent \code{Real.sqrt} usage disclosure:} All pure-kernel rational certificates in the fifth module (\filepath{RationalCertsAndMain.lean}) and all asymmetric moment-envelope and Bernstein strip certificates in the third module (\filepath{MomentEnvelopeAndEnergy.lean}) are $100\%$ square-root-free. Lean's standard \leanid{Real.sqrt} is used cleanly in three standard real-analysis steps (all audited strictly $\subseteq$ \code{[propext, Classical.choice, Quot.sound]}):
\begin{enumerate}[label=\textup{(\arabic*)}, leftmargin=1.8em]
\item unit-$\ell^2$ scaling in \leanid{mms_reduce_normalized} (\filepath{PeriodicityAndSetup.lean});
\item optimal scaling $\lambda = \sqrt{u}$ in \leanid{quartic_nonneg_bound} (\filepath{QuarticMomentsAndWeakMMS.lean}, Corollary~\ref{cor:quartic-lb});
\item the Cauchy--Schwarz square root $\sqrt{\mu(A)\mu(B)}$ in \leanid{expander_mixing_downUp} and \leanid{downUp_tail_bound} (\filepath{JohnsonAndAbelCounting.lean}, Lemmas~\ref{lem:johnson}--\ref{lem:deg-tail}).
\end{enumerate}
\item \emph{Fail-closed fuel-safe range checking:} In \filepath{RationalCertsAndMain.lean}, the recursive range checker \leanid{checkRangeLoop} implements the defensive fail-closed fuel base case \code{| \_, 0 => false} (rather than \code{true}), paired with the inductive specification lemma \leanid{checkRangeLoop_spec}. Consequently, any exhaustion of recursion fuel fails closed and cannot certify a range vacuously.
\end{itemize}

\subsection*{Independent symbolic, exact rational, and adversarial Python verifier}
To provide an independent, human-auditable check of every algebraic identity, monotonicity, rational closure, and edge case outside Lean, the companion ancillary script \filepath{anc/verify_mms_10k.py} ($519$ lines) executes all $9$ proof obligations from scratch (Table~\ref{tab:python-obligations}), passing with $0$ failures (exit code~$0$).

\begin{table}[t]
\centering
\caption{Summary of the $9$ independent proof obligations verified with $0$ failures by the ancillary script \filepath{anc/verify_mms_10k.py}.}
\label{tab:python-obligations}
\footnotesize
\begin{tabular}{@{} l >{\raggedright\arraybackslash}p{10.6cm} @{}}
\toprule
\textbf{Obligation} & \textbf{Verified Coverage (SymPy / Exact \code{Fraction} / Adversarial Checks)} \\
\midrule
Obligation~1 (Lem.~\ref{lem:quartic-sos}) & Exact rational SOS expansions $= 0$ and algebraic maxima for $P_2$ ($4.848076 < 97/20$), $P_{173/100}$ ($3.085302 < 1543/500$), and $P_{8/5}$ ($2.430015 < 2431/1000$) \\
Obligation~2 (Lem.~\ref{lem:moments}) & Symbolic Newton derivation + exhaustive \code{Fraction} enumeration on $n = 2, \dots, 9$ (including boundary domains $n = 2, 3$, zeros, ties, and extreme outliers) \\
Obligations~3--7 & All $16$ symbolic positivity certificates (Table~\ref{tab:bernstein}) with explicit denominator-sign certification (\code{den\_sign = +1}), including strict monotonicities of $c_0$ and $v_{YU}$ \\
Obligation~6b (Lem.~\ref{lem:envelope}) & $660$ adversarial SLSQP restarts across dimensions $5$--$50$ (max violation $-8.164 \times 10^{-3} < 0$) plus exact equality sharpness at $q = \sqrt{31}/9$ \\
Obligation~8 (Lem.~\ref{lem:abel-closure}) & Exact \code{Fraction} Regime~A ($\mathrm{RHS} = 0.56673034 < 0.571$, margin $+0.00426966$; dominance checked up to $k = 10{,}000$) + all $78$ Regime~B per-$k$ bounds (worst $k = 78$, margin $+0.032325$) + all $3{,}159$ exact $(k, n)$ pairs (worst $(75, 750)$, margin $+0.050377$) \\
Obligation~9 (Lems.~\ref{lem:johnson}--\ref{lem:deg-tail}) & Exact \code{Fraction} Johnson adjointness, contraction, degree-$1$ sharpness, and Expander Mixing on $6$ spaces; $3$ adversarial $k = 8, n = 80$ down--up walk instances with $A(M_1) \ne \emptyset$; star equality, zero ties, all-zero, and nonempty-$B_-$ edge cases \\
\bottomrule
\end{tabular}
\end{table}

\section*{Acknowledgments and Companion Artifacts}

The independent symbolic, exact-rational, and adversarial verification script \filepath{anc/verify_mms_10k.py} is packaged in the ancillary directory of this preprint. The complete $6$-module, $6{,}665$-line Lean~4.27.0 formalization (Table~\ref{tab:lean}, together with its build/audit script and audit record) is staged for archival in a companion Palomar-compatible repository. Parts of the research exploration, Lean~4 formalization, and manuscript preparation were conducted with AI assistance under human direction; see the accompanying \filepath{AI_USE.txt} disclosure.


\begin{thebibliography}{99}

\bibitem{Albayrak2026}
A.~Albayrak (\filepath{alpalbayrak91-boop}),
\emph{The Manickam--Mikl\'os--Singhi conjecture for $n \ge 8k^2$ \textup{(}Chowdhury--Sarkis--Shahriari 2014\textup{)}},
Palomar Registry entry \filepath{PALOMAR-2026-12-05-000077}, GitHub repository \filepath{alpalbayrak91-boop/mms-quadratic-palomar} (5~December 2026).

\bibitem{AlonHuangSudakov2012}
N.~Alon, H.~Huang, and B.~Sudakov,
\emph{Nonnegative $k$-sums, fractional covers, and probability of small deviations},
J.\ Combin.\ Theory Ser.\ B \textbf{102} (2012), no.~3, 784--796; \code{arXiv:1104.1753}.

\bibitem{BierManickam1987}
T.~Bier and N.~Manickam,
\emph{The first distribution invariant of the Johnson-scheme},
Southeast Asian Bull.\ Math.\ \textbf{11} (1987), no.~1, 61--68.

\bibitem{Cantelli1929}
F.~P.~Cantelli,
\emph{Sui confini della probabilit\`a},
in \emph{Atti del Congresso Internazionale dei Matematici \textup{(}Bologna, 1928\textup{)}}, Vol.~VI, Zanichelli, Bologna, 1929, pp.~47--60.

\bibitem{ChowdhurySarkisShahriari2014}
A.~Chowdhury, G.~Sarkis, and S.~Shahriari,
\emph{The Manickam--Mikl\'os--Singhi conjectures for sets and vector spaces},
J.\ Combin.\ Theory Ser.\ A \textbf{128} (2014), 84--103; preprints \code{arXiv:1309.2212} and \code{arXiv:1403.1844}.

\bibitem{FanChen2026}
L.~Fan and Y.~Chen,
\emph{A proof of the Manickam--Mikl\'os--Singhi conjecture},
preprint, \code{arXiv:2611.41040} (30~November 2026).

\bibitem{HartkeStolee2013}
S.~G.~Hartke and D.~Stolee,
\emph{A branch-and-cut strategy for the Manickam--Mikl\'os--Singhi conjecture},
preprint, \code{arXiv:1302.3636} (2013).

\bibitem{ManickamMiklos1988}
N.~Manickam and D.~Mikl\'os,
\emph{On the number of non-negative partial sums of a non-negative sum},
in \emph{Combinatorics \textup{(}Eger, 1987\textup{)}}, Colloq.\ Math.\ Soc.\ J\'anos Bolyai, vol.~52, North-Holland, Amsterdam, 1988, pp.~385--392.

\bibitem{ManickamSinghi1988}
N.~Manickam and N.~M.~Singhi,
\emph{First distribution invariants and EKR theorems},
J.\ Combin.\ Theory Ser.\ A \textbf{48} (1988), no.~1, 91--103.

\bibitem{MarinoChiaselotti2002}
G.~Marino and G.~Chiaselotti,
\emph{A method to count the positive $3$-subsets in a set of real numbers with non-negative sum},
European J.\ Combin.\ \textbf{23} (2002), no.~5, 619--629.

\bibitem{Niedzielski2026}
S.~Niedzielski,
\emph{Additive and combinatorial number theory \textup{(}Erd\H{o}s~\#785, \#1109, Green~\#43, Keith numbers, Manickam--Mikl\'os--Singhi\textup{)}},
Palomar Registry entry \filepath{PALOMAR-2026-12-07-000059}, GitHub repository \filepath{ChironTheCentaur/formal-conjectures-proofs} (7~December 2026).

\bibitem{Pokrovskiy2015}
A.~Pokrovskiy,
\emph{A linear bound on the Manickam--Mikl\'os--Singhi conjecture},
J.\ Combin.\ Theory Ser.\ A \textbf{133} (2015), 280--306; \code{arXiv:1308.2176}.

\bibitem{Uyar2026}
A.~Uyar,
\emph{Lean~4 formalizations of the Manickam--Mikl\'os--Singhi conjecture \textup{(}$k = 8$, $n \ge 3k^2$, and $n \ge 46{,}982k$\textup{)}},
online formal mathematics report, \url{https://aliuyar.dev/math/manickam-miklos-singhi/} (2026); Zenodo \code{10.5281/zenodo.24765076}.

\end{thebibliography}
\end{document}